\pdftrailerid{}
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,array,booktabs,xcolor,graphicx,fancyhdr,microtype}
\usepackage[paperwidth=182mm,paperheight=255mm,left=21mm,right=21mm,top=22mm,bottom=20mm,headheight=16pt,headsep=13pt,footskip=28pt]{geometry}
\usepackage[unicode,pdfencoding=auto]{hyperref}
\definecolor{ink}{HTML}{14334A}
\definecolor{body}{HTML}{182B38}
\definecolor{sea}{HTML}{00685D}
\definecolor{clay}{HTML}{A14424}
\definecolor{muted}{HTML}{466072}
\definecolor{rulec}{HTML}{BFD0D3}
\definecolor{mint}{HTML}{82E1C8}
\definecolor{peach}{HTML}{FFAB80}
\hypersetup{pdftitle={Mathematics of Relational Organisation},pdfauthor={Serdar Yaman},
pdfsubject={Working paper 1.0.0. State, records and interventions in finite relational systems. DOI 10.5281/zenodo.25259702},
pdfkeywords={relational organisation, recoverability, finite operator algebras, native dynamics, controlled exchange, quantum information, phase retrieval, records, prediction},colorlinks=true,
linkcolor=sea,urlcolor=sea,citecolor=sea,bookmarksopen=true,bookmarksopenlevel=0,bookmarksnumbered=false,pdfdisplaydoctitle=true}
\newlength\usable
\newcommand{\bodyfont}{\fontsize{11.5}{15.25}\selectfont}
\newcommand{\boxeddisplay}[1]{\begingroup
  \addtolength{\abovedisplayskip}{3pt}%
  \addtolength{\belowdisplayskip}{5pt}%
  \setlength{\abovedisplayshortskip}{\abovedisplayskip}%
  \setlength{\belowdisplayshortskip}{\belowdisplayskip}%
  \[#1\]\endgroup}
\newcommand{\sanssmall}{\sffamily\fontsize{9}{11}\selectfont}
\newcommand{\running}{Mathematics of Relational Organisation}
\newcommand{\division}{}
\newcommand{\accentname}{sea}
\newcommand{\kicker}[1]{{\sffamily\fontsize{9}{11}\selectfont\color{\accentname}\bfseries\textls[95]{#1}\par}\vspace{1pt}}
\newcommand{\bigtitle}[1]{{\fontsize{22}{24}\selectfont\bfseries\color{ink}\raggedright #1\par}\vspace{3pt}}
\newcommand{\topic}[1]{{\fontsize{18}{21}\selectfont\bfseries\color{ink}\raggedright #1\par}\vspace{1pt}}
\newcommand{\subhead}[1]{\par\vspace{3pt}{\sffamily\fontsize{11.8}{14.5}\selectfont\bfseries\color{\accentname}\raggedright #1\par}\nopagebreak}
\newcommand{\closing}[1]{\par\vspace{2pt}{\setlength\leftskip{12pt}\setlength\rightskip{6pt}\color{\accentname}\itshape #1\par}}
\newcommand{\figcap}[2]{{\sffamily\fontsize{9.7}{12.4}\selectfont\color{muted}\raggedright\textbf{\color{\accentname}Figure #1}\enspace #2\par}}
\newcommand{\tocrow}[3]{\noindent\hyperlink{#1}{{\sffamily\bfseries\makebox[23pt][l]{#2}}{\color{ink}#3}\hfill\pageref*{#1}}\par}
\newcommand{\plate}[1]{\par\noindent\makebox[\linewidth][c]{\includegraphics[width=.99\linewidth]{figures/#1.pdf}}\par}
\renewenvironment{thebibliography}[1]{%
  \begin{list}{}{\usecounter{enumiv}\setlength{\leftmargin}{0pt}%
    \setlength{\rightmargin}{0pt}\setlength{\labelwidth}{0pt}\setlength{\labelsep}{0pt}%
    \setlength{\itemindent}{0pt}\setlength{\listparindent}{0pt}%
    \setlength{\topsep}{0pt}\setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}\setlength{\itemsep}{0pt}}%
}{\end{list}}

\begin{document}
\bodyfont\color{body}\raggedbottom
\setlength{\abovedisplayskip}{13pt}
\setlength{\belowdisplayskip}{\abovedisplayskip}
\setlength{\abovedisplayshortskip}{\abovedisplayskip}
\setlength{\belowdisplayshortskip}{\belowdisplayskip}
\setlength{\jot}{3pt}
\pagecolor{ink}\thispagestyle{empty}
\pdfbookmark[0]{Mathematics of Relational Organisation}{book}
\vspace*{13mm}
{\sffamily\bfseries\fontsize{12}{16}\selectfont\color{mint}\textls[120]{SERDAR YAMAN}\par}
\vspace{14mm}
{\color{white}\bfseries\fontsize{35}{41}\selectfont Mathematics of\\Relational\\Organisation\par}
\vspace{11mm}
\makebox[\linewidth][c]{\includegraphics[width=\paperwidth]{figures/front.pdf}}\par
\vfill
{\sffamily\fontsize{11}{15}\selectfont\color{mint}\textbf{What a Record Leaves Open}\hfill
  {\fontsize{10}{12}\selectfont\color{white}Review edition\enspace\textperiodcentered\enspace 1.0.0}\par}
{\sffamily\fontsize{11}{15}\selectfont\color{peach}\textbf{A Guide to the Framework}\hfill
  {\fontsize{10}{12}\selectfont\href{https://doi.org/10.5281/zenodo.25259702}{\textcolor{white}{doi.org/10.5281/zenodo.25259702}}}\par}
\vspace*{2mm}
\clearpage\nopagecolor

\renewcommand{\accentname}{sea}\renewcommand{\running}{Mathematics of Relational Organisation}\renewcommand{\division}{The study}
\pdfbookmark[0]{The question}{bmquestion}
\hypertarget{question}{}\label{question}
\kicker{THE STUDY}\bigtitle{The question}
A record can tell us what happened and still leave open what would happen if we acted. How much of the organisation behind a record must we preserve to answer that second question?\par
\subhead{Abstract}
We study finite systems through the distinctions available to a receiver and the operations that can change them. Two preparations give identical readings on all accessible parts throughout an uninterrupted exchange. The separate states of the two systems and their total correlation also agree at the instant of intervention. A common operation then makes their subsequent readings differ.\par
For an exchange generated by the state of a binary family, we characterise exactly which data predict all finite sequences of exchanges and deterministic operations on the accessible parts. Two unnormalised matrices, taken without an ordering, suffice. We recover them by accessible tests and obtain sharp setting counts for a particular family of probes. After an independent start, comparing the complete visible states after a repeated contact decides whether replacing the interiors between those contacts preserves every subsequent prediction. A fourth probability can be predicted from three measured in other settings.\par
The second part develops the wider framework through its questions about history, cost, dynamics, recording, persistence, clocks, matter and response. It distinguishes finite mathematical results from the additional assumptions used to interpret observations.\par
\subhead{How to read this book}
Part One follows one investigation. Chapter 1 needs no matrix notation. Chapter 2 introduces the few matrix operations used in the argument. The proofs in Chapter 5 can be read in sequence or revisited after the prediction in Chapter 6.\par
Part Two stands on its own. It gives a wider account of the study, with short examples and directions to the original arguments. Readers interested in a particular phenomenon can begin with the map in Chapter 7.\par
All numerical examples in this book are calculated. A probability refers to a law of repeated equivalent preparations. One outcome generally cannot tell us that probability.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Mathematics of Relational Organisation}\renewcommand{\division}{The study}
\pdfbookmark[0]{The main findings}{bmfindings}
\hypertarget{findings}{}\label{findings}
\kicker{THE STUDY}\bigtitle{The main findings}
The study begins with a practical question. If two arrangements look exactly alike, what would we have to do to discover whether they are organised differently?\par
\textbf{An intervention can reveal what an entire history conceals.} In the opening experiment every reading of the visible parts agrees at every instant. Apply the same operation in both trials. The next test then succeeds three times in four for one preparation and once in four for the other.\par
\textbf{For this exchange we can say exactly what is missing.} Keep two tables showing how the visible parts are associated with the two possible signs of interior exchange. The tables let us predict every permitted sequence of contacts and operations. Their names can be forgotten.\par
\textbf{A repeat tests replacement at a chosen break.} Start the interiors and visible parts independently. Repeat the same contact on equivalent trials, keeping the interiors in one series and supplying an independent, identically prepared pair in the other. If the complete visible states then agree, replacement at that break preserves every permitted later prediction. With a correlated start even endless repetitions can miss a difference.\par
\textbf{A reliable record can change what happens next.} A writer can preserve every label it was asked to copy and stop the next motion of the source. Restoring the working clock can also leave a growing archive elsewhere.\par
\textbf{Even a complete list of conserved additive totals can miss a group's identity.} In a network of eight places, seven sets of identical totals each conceal two groups that the allowed moves cannot connect.\par
\textbf{One instrument can predict what a different instrument will read.} A clock reading can fix the frequency of an oscillation in a separate experiment. In each experiment prepare the two specified shells independently of each other and of the interiors. Keep the interior preparation, matching and unit of comparison fixed.\par
Part One develops the first three findings as one investigation. Part Two traces their connections with the rest of the study and shows where each claim reaches its limit.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Mathematics of Relational Organisation}\renewcommand{\division}{Navigation}
\pdfbookmark[0]{Contents}{bmtoc}
\hypertarget{toc}{}\label{toc}
\bigtitle{Contents}\begingroup\setlength\parskip{4.6pt}\fontsize{11.2}{14}\selectfont
\tocrow{question}{}{The question}
\tocrow{findings}{}{The main findings}
\tocrow{sources}{}{The eight source books}
\vspace{4pt}\subhead{Part One  \textperiodcentered{}  What a Record Leaves Open}
\tocrow{ch1}{1}{What must be remembered?}
\tocrow{ch2}{2}{What makes a reading move?}
\tocrow{ch3}{3}{What can the receiver do?}
\tocrow{ch4}{4}{What survives a change of partner?}
\tocrow{ch5}{5}{Which correlations matter?}
\tocrow{ch6}{6}{Can we predict an unseen reading?}
\renewcommand{\accentname}{clay}
\vspace{4pt}\subhead{Part Two  \textperiodcentered{}  A Guide to the Framework}
\tocrow{ch7}{7}{A map of the study}
\tocrow{ch8}{8}{Hidden histories}
\tocrow{ch9}{9}{Tests and their references}
\tocrow{ch10}{10}{How far can a state move?}
\tocrow{ch11}{11}{What a receiver can learn}
\tocrow{ch12}{12}{Five ways to persist}
\tocrow{ch13}{13}{Clocks and the arrival of a record}
\tocrow{ch14}{14}{What makes a group identifiable?}
\tocrow{ch15}{15}{Several readings of one exchange}
\tocrow{ch16}{16}{How to compare descriptions}
\vspace{6pt}
\tocrow{audit}{}{Checking a result}
\tocrow{credits}{}{Proofs, calculations and acknowledgements}
\tocrow{method}{}{Research method}
\tocrow{refs}{}{References}
\endgroup
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Mathematics of Relational Organisation}\renewcommand{\division}{Reading key}
\pdfbookmark[0]{The eight source books}{bmsources}
\hypertarget{sources}{}\label{sources}
\bigtitle{The eight source books}
Each book develops one question. The Roman numerals below identify the sources. In the text a locator such as III, Theorem 5.2 refers to a result in that book. The guide chapters offer a short route back to the argument.\par
\vspace{2.4pt}{\sffamily\bfseries\hyperlink{cite.bib-1}{I\quad What Present Relations Determine} \,\cite{bib-1}\hfill\hyperlink{ch8}{\small Ch. 8}\par}\vspace{-4pt}When does the present settle a return or a prediction?\par
\vspace{2.4pt}{\sffamily\bfseries\hyperlink{cite.bib-2}{II\quad Distinctions in Relation} \,\cite{bib-2}\hfill\hyperlink{ch9}{\small Ch. 9}\par}\vspace{-4pt}What is the reference for a test, a comparison or a counter?\par
\vspace{2.4pt}{\sffamily\bfseries\hyperlink{cite.bib-3}{III\quad Native Dynamics and Reachability} \,\cite{bib-3}\hfill\hyperlink{ch10}{\small Ch. 10}\par}\vspace{-4pt}How does a chosen act move a state, and which targets can it reach?\par
\vspace{2.4pt}{\sffamily\bfseries\hyperlink{cite.bib-4}{IV\quad Records and Prediction} \,\cite{bib-4}\hfill\hyperlink{ch11}{\small Ch. 11}\par}\vspace{-4pt}What can a fixed instrument read, approximate and write?\par
\vspace{2.4pt}{\sffamily\bfseries\hyperlink{cite.bib-5}{V\quad Persistence, Formation and Release} \,\cite{bib-5}\hfill\hyperlink{ch12}{\small Ch. 12}\par}\vspace{-4pt}Which readings, sectors and groups survive a change?\par
\vspace{2.4pt}{\sffamily\bfseries\hyperlink{cite.bib-6}{VI\quad Clocks and the Transfer of Records} \,\cite{bib-6}\hfill\hyperlink{ch13}{\small Ch. 13}\par}\vspace{-4pt}How can a clock, a delayed delivery or a handover be recognised?\par
\vspace{2.4pt}{\sffamily\bfseries\hyperlink{cite.bib-7}{VII\quad The Organisation of Matter} \,\cite{bib-7}\hfill\hyperlink{ch14}{\small Ch. 14}\par}\vspace{-4pt}What identifies a group through exclusion and conversion?\par
\vspace{2.4pt}{\sffamily\bfseries\hyperlink{cite.bib-8}{VIII\quad Composite Exchange and Force Readings} \,\cite{bib-8}\hfill\hyperlink{ch15}{\small Ch. 15}\par}\vspace{-4pt}Which marks, rates and clock readings share a common exchange?\par
\clearpage\pdfbookmark[0]{Part One. What a Record Leaves Open}{part0}
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Mathematics of Relational Organisation}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[1]{1. What must be remembered?}{bmch1}
\hypertarget{ch1}{}\label{ch1}
\kicker{PART ONE\quad / \quad CHAPTER 1}\bigtitle{What must be remembered?}
Each of two systems has an interior and a part we can read. Call the readable part its \textbf{shell}. Each shell can show zero or one. As the systems exchange, we want to predict the chance of reading zero on the first shell.\par
The pair can be prepared in two ways. We have as many fresh trials as we need. We can stop any trial, examine both shells together and choose the most informative test we know. Left to themselves, the shells move. Yet at every stopping point, every shell test gives the same probabilities in both preparations.\par
Now perform a particular operation on the two shells. Use exactly the same operation in both cases. Leave the interiors alone.\par
Immediately afterwards, the complete state of the shells still agrees. Even the rate at which the next exchange runs agrees. Wait a quarter of its cycle. Ask whether the first shell reads zero.\par
\plate{intervention}\vspace{-3pt}\figcap{1}{The first shell before and after the common operation. Each horizontal unit is a quarter of the new cycle. The two probabilities separate from one half and meet again at two units.}
One preparation gives \textbf{three chances in four}. The other gives \textbf{one in four}. This is a difference in what the next trial can show, even though nothing in the uninterrupted shell history distinguishes the preparations.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{What must be remembered?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{The information we threw away}{bmch1s1}
\hypertarget{ch1s1}{}\label{ch1s1}
\kicker{CHAPTER 1}\topic{The information we threw away}
Imagine sorting a collection of paired records. One column describes the interiors together, another the shells together. Each column can be copied perfectly while the association between its entries is lost. In the opening example the two columns separately agree. It matters which entries belong to the same row.\par
There are two signs of interior exchange. A pair in the positive sector keeps its vector when exchanged. A pair in the negative sector changes the sign of its vector. Chapter 2 explains why the distinction can affect a later reading. For now, name the three possible shell preparations \emph{moving}, \emph{double zero} and \emph{double one}. The following table is the actual mixture we will use.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-6\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.35837\usable}>{\raggedright\arraybackslash}p{0.13196\usable}>{\raggedright\arraybackslash}p{0.24516\usable}>{\raggedright\arraybackslash}p{0.26403\usable}@{}}\toprule
\color{\accentname}\bfseries Shell preparation & \color{\accentname}\bfseries Weight & \color{\accentname}\bfseries First pairing & \color{\accentname}\bfseries Second pairing\\\midrule
Moving & $1/2$ & Positive & Positive\\\addlinespace[2.8pt]
Double zero & $1/4$ & Positive & Negative\\\addlinespace[2.8pt]
Double one & $1/4$ & Negative & Positive\\
\bottomrule\end{tabular}\par\endgroup
The total weight of each sign agrees. The moving component is common. Before the intervention the two remaining components stay where they are, regardless of the sign beside them. Their associations are therefore invisible to the entire freely moving shell record.\par
The operation changes which shell states can respond differently to the signs. In the first preparation both of the previously stationary components now favour zero. In the second both favour one.\par
This account uses an ordinary table because these particular alternatives were prepared as a mixture. The question becomes harder when the state has no such prescribed list. We will need a record that also works for coherent superpositions and entangled inputs.\par
\closing{If the columns in a record are all correct, what observation would reveal that their rows had been paired incorrectly?}
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{What must be remembered?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{A return with a missing history}{bmch1s2}
\hypertarget{ch1s2}{}\label{ch1s2}
\kicker{CHAPTER 1}\topic{A return with a missing history}
A much smaller problem reveals the same distinction. A receiver has just changed from blue to red. Has it returned to the colour it held before the preceding change?\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-6\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.25988\usable}>{\raggedright\arraybackslash}p{0.39988\usable}>{\raggedright\arraybackslash}p{0.15988\usable}>{\raggedright\arraybackslash}p{0.17988\usable}@{}}\toprule
\color{\accentname}\bfseries Earlier form & \color{\accentname}\bfseries Forms during the wait & \color{\accentname}\bfseries Present & \color{\accentname}\bfseries Return?\\\midrule
Red & Blue, blue, blue & Red & Yes\\\addlinespace[2.8pt]
Green & Blue, blue, blue & Red & No\\
\bottomrule\end{tabular}\par\endgroup
Knowing the last two visits fails. So does observing any fixed number of recent visits if the intervening run of blue can be longer. By contrast, retaining the last three forms after consecutive repetitions have been removed settles the question whenever the two changes exist.\par
This example separates the length of a record from its use. A receiver with a very long record of attempted visits can lose a distinction that a shorter record of actual changes preserves. A mathematical rule may impose further restrictions. If the lower row is impossible, a short observation can be decisive for a different reason.\par
\subhead{A test for every proposed answer}
Write $x$ for a possible history, $O(x)$ for the report available now and $q(x)$ for the answer we want. The histories giving one report form its \textbf{fibre}. To recover the answer we need precisely
\[O(x)=O(y)\quad\Longrightarrow\quad q(x)=q(y).\]
Necessity follows because a decoder has only the report to work with. For sufficiency, take any history giving the report and return its answer. All choices give the same answer. The condition applies equally to a yes-or-no question, a real number and an entire probability table.\par
This elementary test, developed in \hyperlink{cite.bib-1}{I, Theorem~2.3}, will also tell us how to recognise an incomplete explanation. Find two permitted possibilities on one fibre with different answers.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{What must be remembered?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{A record that stays useful}{bmch1s3}
\hypertarget{ch1s3}{}\label{ch1s3}
\kicker{CHAPTER 1}\topic{A record that stays useful}
The last three distinct runs of colour can be kept up to date if the receiver learns the next colour. A signal saying only that a visit occurred may give too little information. A device which can answer correctly now may be unable to answer after another visit.\par
To state the stronger requirement, choose a set of operations. An ordered list of operations is a \textbf{word}. The empty word asks for a reading now. To each starting state $x$ assign the list of answers for every possible word,
\[\mathcal P(x): w\longmapsto q(T_w x).\]
Here $T_w x$ is the result of applying the listed operations in the given order. For a probabilistic reading, $q$ gives the law of the outcomes. Call $\mathcal P$ the \textbf{response profile}. This extends the continuation test of automata theory \cite{bib-11} to readings that can be probability laws.\par
Two states can share one predictive record precisely when all the answers on this list agree. To see why the record can be updated, consider a reported operation $a$. The new answer for any continuation $w$ is the old answer for $aw$. Equality of the original lists therefore persists. If a report conceals which operation occurred, every allowed interpretation of that report must give the same answers through every subsequent word.\par
\subhead{How much must the receiver store?}
The list may be infinite. Its definition gives an equivalence between preparations, leaving the size and construction of a useful record to be determined. A short description can stand for an entire list if it can be updated and if every distinction it retains can change a future answer.\par
In Chapter 5 the possible durations alone already give infinitely many words. We will represent the entire list by two finite matrices. We will also prove the converse. Whenever two such records differ, an allowed experiment separates them.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{What must be remembered?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{When the direction of travel is missing}{bmch1s4}
\hypertarget{ch1s4}{}\label{ch1s4}
\kicker{CHAPTER 1}\topic{When the direction of travel is missing}
A chain of four sites passes a bit from the first site through two intermediates to the last. A site can hold a copy after passing the bit on. A receiver at the third site therefore has the right bit both when it is about to pass it on and when the process is reversing.\par
In the calibrated example of \hyperlink{cite.bib-6}{VI, Construction~5.2} the probabilities of \textbf{all} site labels agree at two visits. At both visits the third site has received the bit with certainty. At the last site the chance of occupation is $7/32$. The direction in which that chance is changing is opposite.\par
\plate{relay}\vspace{-3pt}\figcap{2}{Probability that the last site is occupied in the four-site relay. The marked readings agree. The tangent segments show opposite currents at the two visits.}
If we could ask for the instantaneous rate of change as well, would that be enough? On the stated two-configuration input sector, with the link strengths known, the answer is yes. The occupation and its signed current predict every later occupation probability under the same unmonitored motion.\par
The word \emph{same} is essential. Changing the final link strength can change the future even when both readings start at zero. In the shell experiment the operation itself will be known. We must look elsewhere for the lost information.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{What must be remembered?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{Three different gaps in a prediction}{bmch1s5}
\hypertarget{ch1s5}{}\label{ch1s5}
\kicker{CHAPTER 1}\topic{Three different gaps in a prediction}
For the relay, let $q$ be the present last-site probability. Write $c$ for the final link strength. On the admissible sector the last two amplitudes have a relative phase fixed up to a real coefficient $h$ in the density matrix. The current is $j=2ch$. For real functions $u_s,v_s$ fixed by the four-site motion, \hyperlink{cite.bib-6}{VI, Theorem~5.3} gives
\[q(s)=v_s^2(1-q)+u_s^2q+u_s v_s\,j/c .\]
The first two terms say where the record is. The last carries the direction. A joint test supplies it. An earlier occupation at a calibrated lag with $u_s v_s\ne0$ also suffices, provided it belongs to the same uninterrupted motion.\par
There are three reasons a forecast can remain open.\par
\textbf{The preparation may be unresolved.} Two states agree on our tests. A different test might distinguish them. The relay is an example.\par
\textbf{The act may be unresolved.} Even a complete starting state cannot tell us which of two permitted procedures a controller will use. The remedy is to specify the procedure or find an answer common to both.\par
\textbf{The calibration may be unresolved.} We know which quantity a calculation predicts, yet two different maps from that quantity to the instrument readings fit the available trials. A further preparation with shared settings can test the proposed map.\par
We will first fix the act and the scale of its parameter. This makes it possible to say exactly which part of the uncertainty belongs to the state. In Chapter 6 we will let the calibration itself become a question.\par
\closing{In the relay a joint reading repairs a missing record. In the opening experiment even the complete shell record needs help. The difference lies in which future operations the record must support.}
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Mathematics of Relational Organisation}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[1]{2. What makes a reading move?}{bmch2}
\hypertarget{ch2}{}\label{ch2}
\kicker{PART ONE\quad / \quad CHAPTER 2}\bigtitle{What makes a reading move?}
A distinction can divide a set of possible histories into two classes. To ask whether two distinctions can be tested together, or how one can change another, we need a rule for combining tests. We now make an explicit choice of that rule.\par
\subhead{The finite stage}
Use a finite-dimensional complex vector space with an inner product. A \textbf{state} is a positive matrix $\rho$ of trace one. Its eigenvalues are nonnegative and sum to one. A yes-or-no test is described by an \textbf{effect} $E$ with $0\le E\le I$. Its yes probability is
\[\operatorname{Tr}(\rho E).\]
The trace sums the diagonal entries in any orthonormal basis. A sharp test is a projection, $E^2=E$. A unit vector $v$ describes the pure state $P_v=|v\rangle\langle v|$. The symbol $|v\rangle$ is a column and $\langle v|$ its conjugate transpose. Multiplying the column by a common phase leaves $P_v$ unchanged.\par
Two parts can be represented on a tensor product. A test on the first acts as $E\otimes I$. The \textbf{marginal} on the first part is the matrix giving all these probabilities. We obtain it by tracing over the other part. A joint test need not reduce to a question on either part separately.\par
The first chapter used only reports and operations. The matrix representation supplies additional structure. It allows us to compare probabilities in different bases and to retain phases that matter for future operations.\par
\closing{A reader can know the state on all accessible tests and still know only a marginal of a larger preparation.}
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{What makes a reading move?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{How a phase becomes a probability}{bmch2s1}
\hypertarget{ch2s1}{}\label{ch2s1}
\kicker{CHAPTER 2}\topic{How a phase becomes a probability}
Consider two mutually exclusive alternatives with vectors $|0\rangle$ and $|1\rangle$. Prepare either of the states
\[|+\rangle=\frac{|0\rangle+|1\rangle}{\sqrt2},
      \qquad
      |-\rangle=\frac{|0\rangle-|1\rangle}{\sqrt2}.\]
Both give equal chances for zero and one. The test $P_+$ accepts the first with certainty and rejects the second with certainty. The relative sign is available to a test which combines the alternatives.\par
More generally, a two-dimensional state in this basis has the form
\[\rho=\begin{pmatrix}p&z\\ \bar z&1-p\end{pmatrix},
       \qquad |z|^2\le p(1-p).\]
The test $P_+$ has probability $1/2+\operatorname{Re}z$. The diagonal entries alone miss this term. A change in the phase of $z$ can change the answer while leaving the original two probabilities untouched.\par
\subhead{An exchange gives another pair of alternatives}
On two matched systems let $S$ interchange their states. It sends $|01\rangle$ to $|10\rangle$ and vice versa. The symmetric and antisymmetric vectors
\[a=\frac{|01\rangle+|10\rangle}{\sqrt2},\qquad
 d=\frac{|01\rangle-|10\rangle}{\sqrt2}\]
satisfy $Sa=a$ and $Sd=-d$. We call these the even and odd signs of exchange. The two vectors each give a half chance for the first bit to be zero. Combining them with equal amplitude and the right relative phase gives $|01\rangle$ with certainty.\par
The mechanism behind the opening puzzle is already visible. A change of relative phase in one basis can move a probability in another.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{What makes a reading move?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{A guide to the matrix operations}{bmch2s2}
\hypertarget{ch2s2}{}\label{ch2s2}
\kicker{CHAPTER 2}\topic{A guide to the matrix operations}
The argument uses a few operations repeatedly. Here is a way to recognise each by the question it answers.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-4\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.34909\usable}>{\raggedright\arraybackslash}p{0.20623\usable}>{\raggedright\arraybackslash}p{0.44432\usable}@{}}\toprule
\color{\accentname}\bfseries Question & \color{\accentname}\bfseries Operation & \color{\accentname}\bfseries Meaning\\\midrule
How likely is this answer? & $\operatorname{Tr}(\rho E)$ & Average the test $E$ in the state $\rho$.\\\addlinespace[2.8pt]
What happens if we turn the system? & $U\rho U^*$ & Apply the same reversible operation to every component. The star is the conjugate transpose.\\\addlinespace[2.8pt]
What can one part see? & $\operatorname{Tr}_C\rho$ & Sum over a basis of the part $C$ that is left unread.\\\addlinespace[2.8pt]
Which alternatives are present? & $\operatorname{rank}\rho$ & Count the nonzero eigenvalues. Their directions span the support.\\\addlinespace[2.8pt]
Can the order matter? & $AB-BA$ & A zero difference means the matrices commute.\\
\bottomrule\end{tabular}\par\endgroup
\subhead{Reading one entry by hand}
Prepare the two bits in the vector $a=(|01\rangle+|10\rangle)/\sqrt2$. If we inspect only the first bit, each outcome has probability one half. To calculate its off-diagonal entry, pair the amplitude for $00$ with that for $10$ and the amplitude for $01$ with that for $11$. Each product is zero. The first bit is blank.\par
The same is true for the second bit, and also for the vector $d$ with the minus sign. A joint test onto $a$ nevertheless accepts $a$ with certainty and rejects $d$. This is the example to keep in mind when the later argument discards some blocks of a matrix and keeps others.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{What makes a reading move?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{The reference belongs to the test}{bmch2s3}
\hypertarget{ch2s3}{}\label{ch2s3}
\kicker{CHAPTER 2}\topic{The reference belongs to the test}
A \textbf{family} is a specified algebra of tests, closed under the algebraic operations and adjoints and containing the identity. It has its own way to count alternatives. In a direct sum of full matrix blocks, take one copy of each block and give each minimal projection trace one. Call this the own trace. Write $n$ for the own trace of the identity.\par
The family's \textbf{blank} is the density $I/n$ with respect to that trace. If its own density has eigenvalues $p_i$, the reference cost in natural units is
\[c=\log n-H,\qquad H=-\sum_i p_i\log p_i .\]
A zero weight contributes zero. An equal distribution has zero cost. A single occupied alternative has cost $\log n$. This quantity measures departure from a declared reference. Comparing two costs requires saying which alternatives are counted.\par
\subhead{A three-level check}
Give three alternatives equal weights. A reader asks only whether the first alternative occurred. Its two outcomes have weights $1/3$ and $2/3$.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-6\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.25443\usable}>{\raggedright\arraybackslash}p{0.32715\usable}>{\raggedright\arraybackslash}p{0.29079\usable}>{\raggedright\arraybackslash}p{0.12715\usable}@{}}\toprule
\color{\accentname}\bfseries Description & \color{\accentname}\bfseries Reference weights & \color{\accentname}\bfseries Actual weights & \color{\accentname}\bfseries Cost\\\midrule
Three alternatives & Equal thirds & Equal thirds & $0$\\\addlinespace[2.8pt]
Binary question & Equal halves & $1/3,\ 2/3$ & $0.0566$\\
\bottomrule\end{tabular}\par\endgroup
The second outcome contains twice as many underlying alternatives as the first. Passing to a binary algebra changes the reference. The apparent increase is accounted for by that multiplicity, called its \emph{room} in \hyperlink{cite.bib-2}{II, Definition~3.1}.\par
For the present argument we need just one consequence. An exchange with two signs is a binary family, even when one sign has many more vectors than the other. Its own weights are the probabilities of those signs. They are not divided again by the dimensions of the sign spaces.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{What makes a reading move?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{From a state to an act}{bmch2s4}
\hypertarget{ch2s4}{}\label{ch2s4}
\kicker{CHAPTER 2}\topic{From a state to an act}
For a positive distribution, changing the weights by small amounts of total zero changes the cost to first order by $\sum_i (\log p_i)\,dp_i$. A common constant in the coefficients cancels. The matrix counterpart uses the logarithm of the family's own density.\par
We take the \textbf{native act} of a selected family to be conjugation by the unitary generated by this logarithmic slope. If $h$ is the restricted density in its own trace, embed $K=\log_+h$ back in the stage and put
\[U_t=e^{itK},\qquad \rho_t=U_t\rho U_t^* .\]
Here $\log_+$ means the ordinary logarithm on positive eigenvalues with value zero on the kernel. The parameter $t$ is the \textbf{extent} of the act. A physical duration requires a separate clock comparison.\par
The family keeps its own state. In its own algebra $h$ commutes with $K$, so every expectation in that algebra remains fixed. Its slope therefore stays fixed throughout a single act. Other readings can change.\par
\subhead{The binary formula}
For a Hermitian involution $G$, so $G^*=G$ and $G^2=I$, put $s=\operatorname{Tr}(\rho G)$. The two sign probabilities are $(1\pm s)/2$. Removing a common phase leaves
\[\Delta(s)=\log\frac{1+s}{1-s},\qquad
 U_t=\cos\!\left(\tfrac12t\Delta(s)\right) I
       +i\sin\!\left(\tfrac12t\Delta(s)\right) G .\]
This formula holds for $|s|<1$. At zero the weights agree and the unitary is the identity. At $|s|=1$ the state occupies only one sign, so it is stationary. These statements use \hyperlink{cite.bib-2}{II, Theorem~6.5} and \hyperlink{cite.bib-3}{III, Lemma~1.26}.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{What makes a reading move?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{How fast can a distinction change?}{bmch2s5}
\hypertarget{ch2s5}{}\label{ch2s5}
\kicker{CHAPTER 2}\topic{How fast can a distinction change?}
As one weight approaches zero the logarithmic gap grows. At the same time the amplitude available in that sign vanishes. Neither the gap nor the reference cost alone measures the speed of a ray.\par
For a pure state with positive-sign weight $p$ the squared projective speed is the variance of the two logarithms. It equals
\[p(1-p)\left(\log\frac{p}{1-p}\right)^2 .\]
It vanishes at balance and tends to zero at either pure-sign limit. The maximum lies strictly inside the interval.\par
\plate{speed}\vspace{-3pt}\figcap{3}{Squared speed of a pure state in a binary family. The two peaks exchange roles when the names of the signs are reversed.}
On a fixed full matrix stage of dimension $d$, \hyperlink{cite.bib-3}{III, Theorem~5.6} determines the greatest squared speed $V_d$ and gives every tangent direction at that speed. For two distinct pure states the infimum of accumulated absolute extent is their projective angle divided by $\sqrt{V_d}$. For unit vectors $v,w$ that angle is $\arccos|\langle v,w\rangle|$. No finite word attains the infimum, although two binary acts suffice to reach the target and finite words approach the bound with exact endpoints.\par
The distinction between a reachable target and an attained minimum will return when we ask what it costs to separate two parts.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{What makes a reading move?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{A determined motion still needs a choice}{bmch2s6}
\hypertarget{ch2s6}{}\label{ch2s6}
\kicker{CHAPTER 2}\topic{A determined motion still needs a choice}
Several families can act simultaneously. As one changes a reading of another, the second may acquire an occupied level that was absent at the start. Its logarithm near zero makes the ordinary smooth arguments delicate.\par
For a fixed finite list of families and constant real weights, \hyperlink{cite.bib-3}{III, Theorem~2.2} gives a unique solution for all real extents, even through changes of marginal rank. The spectrum in each central block of the complete stage is fixed. The weighted sum of the participating costs is conserved. Costs of the receiving families remain differentiable through the changes of rank.\par
That result determines the motion \textbf{once the list is given}. In \hyperlink{cite.bib-3}{III, Example~4.14} (§4.9, Figure III.2), two different binary families start from the same input, have the same weights and act for the same extent. The local spectra and the complete scalar cost histories agree throughout.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-4\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.49045\usable}>{\raggedright\arraybackslash}p{0.24516\usable}>{\raggedright\arraybackslash}p{0.26403\usable}@{}}\toprule
\color{\accentname}\bfseries Reading at the endpoint & \color{\accentname}\bfseries First family & \color{\accentname}\bfseries Second family\\\midrule
Equal labels in the original two local bases & $1/11$ & $9/11$\\\addlinespace[2.8pt]
Unequal labels & $10/11$ & $2/11$\\
\bottomrule\end{tabular}\par\endgroup
Any single probability forecast made from those common data misses at least one of the two equal-label probabilities by $4/11$ or more. Even supplying the exact starting state cannot identify the chosen family.\par
Our subsequent calculation fixes the exchange and every intervention before comparing the preparations. The missing datum will then belong to their organisation. That is a different source of uncertainty.\par
\closing{A proof of uniqueness answers a question about prescribed dynamics. A proof that the dynamics themselves are forced must also rule out the other admissible choices.}
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Mathematics of Relational Organisation}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[1]{3. What can the receiver do?}{bmch3}
\hypertarget{ch3}{}\label{ch3}
\kicker{PART ONE\quad / \quad CHAPTER 3}\bigtitle{What can the receiver do?}
A probability written on a page can serve as input to another calculation. A physical receiver has to acquire its record through an operation. We need to distinguish the information in its test from the act that writes the result.\par
\subhead{What the available tests span}
A reader knows the probability of a red light and the probability of a green light. Each is one half. Did they ever come on together?\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-8\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.23244\usable}>{\raggedright\arraybackslash}p{0.18593\usable}>{\raggedright\arraybackslash}p{0.19755\usable}>{\raggedright\arraybackslash}p{0.19755\usable}>{\raggedright\arraybackslash}p{0.18593\usable}@{}}\toprule
\color{\accentname}\bfseries Paired trials & \color{\accentname}\bfseries Both on & \color{\accentname}\bfseries Red alone & \color{\accentname}\bfseries Green alone & \color{\accentname}\bfseries Both off\\\midrule
First law & $1/2$ & $0$ & $0$ & $1/2$\\\addlinespace[2.8pt]
Second law & $0$ & $1/2$ & $1/2$ & $0$\\
\bottomrule\end{tabular}\par\endgroup
Both separate reports agree. Even though the joint event can be written as a product of two indicator functions, its expectation cannot be recovered from those two expectations.\par
On a finite matrix stage the same distinction is expressed by the \textbf{real linear span} of the measured effects, including the identity. Every linear combination has a computable expectation. Conversely, on the full state space an observable outside this span has different expectations at two states with all those readings equal.\par
For the converse, take the component of the observable orthogonal to the span in the trace inner product. It is traceless. Small positive and negative multiples added to a strictly positive blank give the two states. At a particular record positivity can force a smaller support and allow additional conclusions. The global statement and the local one are separated in \hyperlink{cite.bib-4}{IV, Theorem~1.5} and \hyperlink{cite.bib-4}{IV, Theorem~1.9}.\par
The opening example grants the reader every shell effect. Merely adding another final test of the uninterrupted shells cannot help.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{What can the receiver do?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{What a write can change}{bmch3s1}
\hypertarget{ch3s1}{}\label{ch3s1}
\kicker{CHAPTER 3}\topic{What a write can change}
Prepare a bit in a coherent superposition. Let a ready register copy the two basis labels by the isometry
\[|0\rangle\longmapsto |0,0\rangle,\qquad
 |1\rangle\longmapsto |1,1\rangle .\]
For equal positive amplitudes the joint output is $(|0,0\rangle+|1,1\rangle)/\sqrt2$. The original label probabilities are intact, and the two labels agree with certainty. The first bit alone now has density $I/2$. Before the write the test $P_+$ succeeded with certainty. Afterwards it succeeds with probability one half.\par
A change in the input to the next act can matter twice. It changes the state being moved. It can also change the slope that moves it. A blank bit makes every family acting on that bit alone stationary. In \hyperlink{cite.bib-4}{IV, Construction~6.4} a native sequence gives certain return if left unrecorded and return probability one half if a record is inserted.\par
\subhead{Which state sets the slope?}
Suppose we have written several alternatives with distinguishable pointer labels and left the whole preparation unread. For a binary generator the relevant number is the expectation calculated on that whole input to the act. One can compute the final joint law and then ask for its conditional probabilities.\par
Computing a separate logarithmic slope in each conditional branch would in general give a different law. For example, opposite nonzero means can average to zero. The common act is then stationary even though each branch mean considered separately would give a nonzero gap.\par
A controlled operation which actually reads a pointer and uses it in the coupling is another admissible experiment when specified. Throughout Chapter 5 our shell controls are predetermined. Their hidden intermediate outcomes never select the next native slope.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{What can the receiver do?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{Fixed controls with explicit resources}{bmch3s2}
\hypertarget{ch3s2}{}\label{ch3s2}
\kicker{CHAPTER 3}\topic{Fixed controls with explicit resources}
It may seem difficult to use the same operation on two unknown inputs if every native act computes a slope from its input. A simple device solves a useful part of this problem.\par
Let $J$ embed an input space isometrically into a larger ready space, so $J^*J=I$. A binary generator $G$ has one mean $c$ for every such input precisely when
\[J^*GJ=cI .\]
Indeed, evaluating on every unit input fixes the quadratic form and hence the Hermitian operator. For $0<|c|<1$ the native gap is then known in advance.\par
\subhead{A transfer in two acts}
Take input and intended output isometries $J,K$ with orthogonal ranges. Independent flag values can separate their ranges. In the two copies of the input space, let $Z$ distinguish the copies and $X$ interchange them. Use
\[G_1=(Z+X)/\sqrt2,\qquad G_2=(X-Z)/\sqrt2\]
on their sum, extending both by the identity on the rest. Starting in the first copy, the first mean is $1/\sqrt2$. At extent $\pi/\log(3+2\sqrt2)$ the action is $G_1$ up to phase, placing the data equally in the two copies. The recomputed second mean is again $1/\sqrt2$. At the same extent $G_2$ sends the data into the second copy.\par
This is the construction of \hyperlink{cite.bib-4}{IV, Proposition~4.3}. It acts on every vector with the same relative phases, hence also on mixtures and on inputs entangled with an untouched third system. The data, ready space and chosen isometries must be supplied. We will use the construction for a shell unitary and for a control that leaves a result in an inaccessible register.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{What can the receiver do?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{What a fixed apparatus cannot copy}{bmch3s3}
\hypertarget{ch3s3}{}\label{ch3s3}
\kicker{CHAPTER 3}\topic{What a fixed apparatus cannot copy}
The preceding device realises a specified isometry on its ready domain. Consider a different task. The apparatus must reproduce an active native act at a fixed nonzero extent for every input state. It receives a fixed finite number of independent copies of that state and uses ordinary fixed instruments.\par
Along an affine segment of inputs, a probability from $k$ copies is a polynomial of degree at most $k$. Each copy contributes one affine factor in the tensor expansion \cite{bib-12}. Pulling the final test back through a fixed apparatus leaves that degree bound intact.\par
For a native act a coherence can instead contain a factor of the form
\[(1-u)\exp\!\left(it\log
       \frac{(1-u)\lambda+u}{(1-u)\mu}\right),
 \qquad 0\le u<1,\]
where $\lambda$ and $\mu$ are distinct positive weights. Its magnitude shrinks to zero while its phase keeps winding. Were this a polynomial, dividing out its zero at $u=1$ would leave a polynomial of constant modulus on an interval. Such a polynomial is constant, contradicting the changing phase. \hyperlink{cite.bib-4}{IV, Theorem~4.7} constructs the required segment for every family active somewhere.\par
\subhead{Approximation is a separate resource question}
For a data cell of dimension $n$, take $k$ additional independent preparations per setting for $n^2-1$ settings. A fixed two-act construction approximates a specified native word or joint flow, including its action on correlations with a bystander. The trace-distance bound in \hyperlink{cite.bib-4}{IV, Proposition~4.8} is
\[\min\{1,(1+e^T)(n(n^2-1)/k)^{1/4}\},\]
where $T$ bounds the accumulated extent with the stated weights. The estimate requires no common spectral floor. It can be uninformative at small sample sizes.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{What can the receiver do?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{A clock that can leave a record}{bmch3s4}
\hypertarget{ch3s4}{}\label{ch3s4}
\kicker{CHAPTER 3}\topic{A clock that can leave a record}
A cycle of labels gives a way to order readings. An archive requires somewhere to put each answer. A cycle which restores a working system can still enlarge its archive on every round.\par
In \hyperlink{cite.bib-6}{VI, Construction~3.3} one initial operation writes a sector flag. Each round then advances a clock, writes two pointers and uses the recorded signs to restore the work marginal. The pointers remain available. The construction starts with an independent ready flag and two ready qubits for each round.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-6\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.13321\usable}>{\raggedright\arraybackslash}p{0.21655\usable}>{\raggedright\arraybackslash}p{0.21655\usable}>{\raggedright\arraybackslash}p{0.43321\usable}@{}}\toprule
\color{\accentname}\bfseries Rounds & \color{\accentname}\bfseries Ready qubits & \color{\accentname}\bfseries Native acts & \color{\accentname}\bfseries Positive history labels\\\midrule
1 & 3 & 5 & 5\\\addlinespace[2.8pt]
2 & 5 & 9 & 17\\\addlinespace[2.8pt]
4 & 9 & 17 & 257\\\addlinespace[2.8pt]
8 & 17 & 33 & 65,537\\
\bottomrule\end{tabular}\par\endgroup
The last column counts $4^N+1$ alternatives in this construction. The restored state on the work cells is the same at each round boundary. An observer who looks only at those cells may fail to notice that the complete history is accumulating elsewhere.\par
\subhead{What our receiver is allowed to use}
We give our shell reader deterministic operations on the joint shell space, including those realised by adding independent ready resources and leaving their outputs outside the subsequent exchange. No old auxiliary can be consulted again. Each new probe starts with an equivalent preparation. Preparing a new trial is distinct from restoring a marginal of an old one.\par
These permissions are strong. With only reversible shell operations the reader can miss differences which an allowed preparation exposes. We will give an explicit example. Stating these permissions now makes the later claim of completeness testable.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Mathematics of Relational Organisation}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[1]{4. What survives a change of partner?}{bmch4}
\hypertarget{ch4}{}\label{ch4}
\kicker{PART ONE\quad / \quad CHAPTER 4}\bigtitle{What survives a change of partner?}
Suppose a receiver has stored its answer. We open a contact, wait, close it and find the answer unchanged. Did the contact preserve the record? It might have carried the record away and brought it back. It might also have been incapable of moving it in the first place.\par
A \textbf{sector} is a subspace in which we want every initial state to stay. Write $P$ for its projection. For one binary encounter $g$, test all extents. There are exactly two ways for a sector to be stable under this encounter, by \hyperlink{cite.bib-5}{V, Theorem~5.8}.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-4\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.29988\usable}>{\raggedright\arraybackslash}p{0.22988\usable}>{\raggedright\arraybackslash}p{0.46988\usable}@{}}\toprule
\color{\accentname}\bfseries Reason & \color{\accentname}\bfseries Matrix test & \color{\accentname}\bfseries What happens\\\midrule
The coupling preserves the sector & $Pg=gP$ & Neither sign rotation can carry a state out.\\\addlinespace[2.8pt]
The coupling is silent there & $PgP=0$ & Every initial mean in the sector vanishes. The native gap is zero.\\
\bottomrule\end{tabular}\par\endgroup
Take a bit starting at zero and let $g$ flip the two basis vectors. Its mean is zero. Now include an independent register. With weight three quarters let the enlarged distinction act as the identity and with weight one quarter let it act as the flip. Form \textbf{one} native act on the two blocks together.\par
The common mean is now three quarters. The flip block acquires a nonzero rotation. Some probability leaves the proposed sector. With this enlargement available, stability for the whole menu requires commutation with each coupling.\par
The register matters through the changed distinction. Tensoring the old distinction with an untouched identity would give exactly its old mean.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{What survives a change of partner?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{Moving the whole and moving a part}{bmch4s1}
\hypertarget{ch4s1}{}\label{ch4s1}
\kicker{CHAPTER 4}\topic{Moving the whole and moving a part}
Picture three places carrying three different labels. We want a state in which any two places, read in the same basis, always give different labels. One solution on three three-level cells is the coherent sum of the six permutations of the labels, with a minus sign for every odd permutation. Each ordering has weight one sixth.\par
This is a \textbf{complete fold}. Any exchange of two places changes the vector's sign. The density stays fixed. The same construction works with $k$ places and $k$ labels. We will see in Chapter 14 how to recognise it from exclusion and how a stationarity test can force it.\par
Now prepare two independent complete folds. Exchange the complete copies and both tests still pass. Instead, let the first constituent of each fold exchange with its counterpart. What is the chance that the original left group still passes its test?\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-6\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.24603\usable}>{\raggedright\arraybackslash}p{0.19988\usable}>{\raggedright\arraybackslash}p{0.26142\usable}>{\raggedright\arraybackslash}p{0.29219\usable}@{}}\toprule
\color{\accentname}\bfseries Labels per fold & \color{\accentname}\bfseries Before contact & \color{\accentname}\bfseries Halfway in phase & \color{\accentname}\bfseries Full constituent swap\\\midrule
Two & $1$ & $5/8$ & $1/4$\\\addlinespace[2.8pt]
Three & $1$ & $5/9$ & $1/9$\\\addlinespace[2.8pt]
Four & $1$ & $17/32$ & $1/16$\\
\bottomrule\end{tabular}\par\endgroup
For a relative phase $\phi$, \hyperlink{cite.bib-7}{VII, Proposition~2.4} gives the loss as $(1-k^{-2})\sin^2(\phi/2)$. The first constituent of the other fold is blank and independent of its new partners at full exchange. The chance of passing drops to $1/k^2$.\par
After the swap we could follow the constituent to its new location and test the fold there. The two questions differ in the choice of which places count as the same group. The inverse operation restores the original arrangement.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{What survives a change of partner?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{The missing place in a conversion}{bmch4s2}
\hypertarget{ch4s2}{}\label{ch4s2}
\kicker{CHAPTER 4}\topic{The missing place in a conversion}
Imagine a conversion which must temporarily occupy two places. When both are free, an indirect route works. If one is occupied, the same route may be closed even though all the totals on either side of the conversion still agree.\par
In \hyperlink{cite.bib-7}{VII, Theorem~7.1} the eight places are $a,b,c,n,B,C,x,y$. A word names the occupied places. The basic moves, reversible when the destination places are free, are
\[a\leftrightarrow bcn,\quad bc\leftrightarrow xy,\quad x\leftrightarrow y,
  \quad B\leftrightarrow bh,\quad C\leftrightarrow ch,\qquad h=x,y.\]
With no other occupants we can go from $a$ to $bcn$ and then to $nxy$. Place $B$ and $c$ in the background. We want to go from $aBc$ to $nxyBc$. The intermediate step would need the occupied place $c$.\par
\subhead{Could a longer route get around the blockage?}
Read each letter now as zero or one. The three totals
\[Q=b-c+B-C,\quad U=a+n,\quad V=2a+b+c+2B+2C+x+y\]
are unchanged by every move. Both endpoints give $(0,1,5)$. To cross from $a$ to $n$ we must at some stage have $a$ present and both $b,c$ absent. At that moment $Q=0$ forces $B=C$. Then $V-2=2(B+C)+x+y$ is at most two or at least four. It cannot be three.\par
No detour can succeed. Adding the direct move $a\leftrightarrow nxy$ joins the two arrangements immediately and keeps the three totals. Chapter 14 shows how often this happens over the entire network.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{What survives a change of partner?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{How a return changes the next round}{bmch4s3}
\hypertarget{ch4s3}{}\label{ch4s3}
\kicker{CHAPTER 4}\topic{How a return changes the next round}
Prepare a blank and a marked partner independently, in the product state $(I/d)\otimes\rho$. For a swap $S$, the identity $\operatorname{Tr}[S(A\otimes B)]=\operatorname{Tr}(AB)$ gives mean $1/d$ for every marked state $\rho$. After discarding the blank partner, the difference of the marked state from blank is multiplied by
\[f=\cos^2\!\left(\frac t2\log\frac{d+1}{d-1}\right).\]
Equal contacts with a fresh independent blank each time multiply the difference by $f^n$ after $n$ rounds. For two qubits this is the partial swap of Ziman and colleagues \cite{bib-13}. Here the mean fixes the angle, as in \hyperlink{cite.bib-5}{V, Proposition~3.7}.\par
Keep the same partner instead and the two phases add coherently. The second reading uses the cosine squared of twice the angle. For example, choose a quarter-cycle per encounter.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-10\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37988\usable}>{\raggedright\arraybackslash}p{0.11988\usable}>{\raggedright\arraybackslash}p{0.11988\usable}>{\raggedright\arraybackslash}p{0.11988\usable}>{\raggedright\arraybackslash}p{0.11988\usable}>{\raggedright\arraybackslash}p{0.13988\usable}@{}}\toprule
\color{\accentname}\bfseries Contacts & \color{\accentname}\bfseries 0 & \color{\accentname}\bfseries 1 & \color{\accentname}\bfseries 2 & \color{\accentname}\bfseries 3 & \color{\accentname}\bfseries 4\\\midrule
Same partner & $1$ & $1/2$ & $0$ & $1/2$ & $1$\\\addlinespace[2.8pt]
Fresh blank each time & $1$ & $1/2$ & $1/4$ & $1/8$ & $1/16$\\
\bottomrule\end{tabular}\par\endgroup
The entries are fractions of the initial contrast. The first contact gives no evidence about whether a replacement will take place.\par
For dynamics generated by a fixed finite Hamiltonian, simultaneous returns of the phases bring the state arbitrarily close to its start. A prescribed irreversible relaxation for all positive times may therefore have no such finite parent. See \hyperlink{cite.bib-5}{V, Theorem~3.4}. For fresh contacts the supply grows with the duration of the experiment. Each finite run has its own finite account.\par
A record of the first departure raises another issue. A returning mark can restore today's occupation. It cannot undo a departure already written in a retained history.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{What survives a change of partner?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{Two preparations with the same first loss}{bmch4s4}
\hypertarget{ch4s4}{}\label{ch4s4}
\kicker{CHAPTER 4}\topic{Two preparations with the same first loss}
Keep the bits recording the successive shell visits. Call a trial a survivor after $n$ contacts if all $n$ bits are zero. In \hyperlink{cite.bib-7}{VII, Theorem~6.2} the same shell returns. Let $x$ be the imbalance on the \textbf{unread} shell, starting at one. For extent one the next conditional chance of first exit is $a$. Update the imbalance and the probability $S$ of surviving by
\[a=\tfrac34\sin^2(\operatorname{atanh}(x/2)),\qquad
 x\gets x(1-2a),\qquad S\gets S(1-a).\]
\plate{survival}\vspace{-3pt}\figcap{4}{Survival after equal numbers of contacts. Both protocols start with the same loss. The vertical scale shows probability, with a common starting value of one.}
As the imbalance weakens, the next exit becomes less likely. The survival falls like a positive constant times $n^{-1/4}$ in \hyperlink{cite.bib-7}{VII, Theorem~6.3}. With fresh output groups and a fresh biased register in \hyperlink{cite.bib-7}{VII, Theorem~6.5}, choose bias one half and extent one. Every round has the first round's hazard. Survival is then $(1-a_1)^n$.\par
Both curves describe calculated first-exit records. Neither curve by itself identifies how the source was built.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{What survives a change of partner?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{What keeps the hazard constant?}{bmch4s5}
\hypertarget{ch4s5}{}\label{ch4s5}
\kicker{CHAPTER 4}\topic{What keeps the hazard constant?}
In the fresh-receiver experiment, a source still holding its load has weight $q$. The occupied part contributes mean $\alpha$ to the next distinction when considered on its own. What should the distinction do when the load has already left?\par
Let it read a fresh binary register with mean $\alpha$ on the empty part. Then the unread mean is
\[q\alpha+(1-q)\alpha=\alpha .\]
The chance of a transfer conditional on a remaining load stays at $(1-\alpha^2)\sin^2(t\operatorname{atanh}\alpha)$. The register is doing essential work on the trials that have already left the survival count. A generator recomputed only on the survivors would miss that contribution.\par
\subhead{The same survival law by a different route}
For the returning shell we can instead lengthen the next act. Fix a small positive hazard $a<1/2$. With $x_0=1$, take
\[x_j=(1-2a)^j,\qquad
       t_j=\frac{\arcsin\sqrt{4a/3}}{\operatorname{atanh}(x_{j-1}/2)} .\]
The exit chance per round is again constant. The extent needed to maintain it grows geometrically. Survival decays geometrically by round and as a power of accumulated shell extent. See \hyperlink{cite.bib-7}{VII, Proposition~6.4}.\par
The same survival data by round can therefore be compatible with renewal or with an increasingly expensive return. To compare the experiments, record which partners came back, which event counted as loss, and how the intervals were set.\par
\closing{A change of partner can change a forecast. The converse question is more interesting. When could a partner be replaced without any possible future test detecting the replacement?}
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{What survives a change of partner?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{The advantage of an independent start}{bmch4s6}
\hypertarget{ch4s6}{}\label{ch4s6}
\kicker{CHAPTER 4}\topic{The advantage of an independent start}
Separate the two interiors, taken together, from the two shells, taken together. Write $V$ for the swap of the interiors and $S$ for the swap of the shells. Exchanging the two complete systems is $G=V\otimes S$ in this ordering.\par
Begin with a product $\Gamma\otimes\sigma$ across the interior and shell groups. Each group may have any correlations within it. Put $r=\operatorname{Tr}(\Gamma V)$ and $z=\operatorname{Tr}(\sigma S)$. The joint mean is $rz$. Set $\phi=t\Delta(rz)$ for $|rz|<1$. Expanding the binary unitary and tracing out the interiors gives \hyperlink{cite.bib-8}{VIII, Theorem~1.1},
\[\sigma_t=\cos^2(\phi/2)\sigma+\sin^2(\phi/2)S\sigma S
                    +\tfrac{ir}{2}\sin\phi\,(S\sigma-\sigma S).\]
Reversing $r$ also reverses the phase. Every shell reading is unchanged. At a sharp joint mean the state stays fixed.\par
To learn $|r|$, specialise to a product \textbf{within} the shell pair as well. Take $\sigma=(I/2)\otimes\rho_B$ with known nonzero contrast $x$ on the second shell. Then $z=1/2$. At extent one the remaining fraction of the mark is $\cos^2(\operatorname{atanh}(r/2))$. It falls strictly as $|r|$ rises from zero to one, so one exact probability suffices. See \hyperlink{cite.bib-8}{VIII, Proposition~1.2}.\par
Why specify the product? Take the diagonal state $\operatorname{diag}(1/2,0,1/4,1/4)$ in the order $00,01,10,11$. The first shell is blank and the second has weights $3/4,1/4$. Yet the swap mean is the sum of the $00$ and $11$ weights, namely $3/4$.\par
Now keep the interiors. The exchange can correlate them with the shells. Knowing $r$ and the new shell state may no longer justify using the formula again. The example in Chapter 1 begins at precisely this kind of difficulty.\par
We need a way of keeping the relevant associations that works at every stage, including after an operation we have yet to choose.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Mathematics of Relational Organisation}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[1]{5. Which correlations matter?}{bmch5}
\hypertarget{ch5}{}\label{ch5}
\kicker{PART ONE\quad / \quad CHAPTER 5}\bigtitle{Which correlations matter?}
A receiver has a more demanding task than predicting the next point of a curve. Tomorrow someone may decide to turn the shells, erase them, write a fresh state, or let them continue. Which facts about today's preparation would let us answer \textbf{all} those questions?\par
We will find that the interiors can be very large while the required record stays the same size. A pair of tables on the shells is enough. Each table describes a shell state and the weight it carries. The receiver need not even know which table has which name.\par
\subhead{The experiment changes the question}
Pollock and colleagues \cite{bib-9} compare processes through interventions. The output depends multilinearly on the controls. A shared classical label can also select a sequence of channels \cite{bib-14}. Our exchange recomputes a logarithmic rate from the state left by a control. Mixtures of controls need not give mixtures of the later answers. We will prove the required equivalence directly for this dynamics.\par
In \hyperlink{cite.bib-5}{V, Example~4.8} the same present label statistics conceal different conditional answers. In \hyperlink{cite.bib-8}{VIII, Proposition~1.3} the same shell state gives different repeat forecasts depending on whether the interiors return. Here the entire uninterrupted shell history agrees, the intervention is common, and the later local probabilities differ without conditioning on any label.\par
First we reconstruct the two preparations of Chapter 1. Then we allow an arbitrary joint state, find a record that updates through every step and show that accessible experiments recover exactly that record. Carrying the whole joint state forward would also predict everything, at the price of preserving distinctions the receiver can never use.\par
\subhead{A useful reading order}
The opening calculation needs only two vectors with opposite exchange signs. The general proof uses the same separation of signs with matrices in place of vectors. Readers interested first in the consequence can go directly to \emph{When can we replace the interiors?} and return to the proof.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Which correlations matter?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{The two preparations}{bmch5s1}
\hypertarget{ch5s1}{}\label{ch5s1}
\kicker{CHAPTER 5}\topic{The two preparations}
Each interior is a bit with complex amplitudes. Each shell is another such bit. Write the interior pair first and the shell pair second. On either pair use the vectors $a,d$ of Chapter 2 and put $b=|00\rangle$, $c=|11\rangle$. Only $d$ changes sign on exchange.\par
Use interior states $C_+=P_a$, $C_-=P_d$. For the moving shell preparation use the first of the orthonormal vectors
\[\psi=(\sqrt3\,a+i d)/2,\qquad \psi^\perp=(a-i\sqrt3\,d)/2 .\]
Take $(k_+,l_+)=(b,c)$ and $(k_-,l_-)=(c,b)$. The table of Chapter 1 now has the following matrix form for $e=+1,-1$,
\[\rho_e=C_+\otimes\left(\tfrac12P_\psi+\tfrac14P_{k_e}\right)
                     +C_-\otimes\tfrac14P_{l_e}.\]
The shell mean of $S$ in $\psi$ is $3/4-1/4=1/2$. The other two terms have opposite joint signs and equal weights. Thus the whole exchange has mean $1/4$, giving gap $\log(5/3)$ in both trials.\par
The last two shell densities stay fixed. In the first term the $a,d$ amplitudes acquire phases $e^{i\theta/2},e^{-i\theta/2}$ respectively, with $\theta=t\log(5/3)$. The probability of $01$ in that term is
\[\left|\frac{\sqrt3\,e^{i\theta/2}+i e^{-i\theta/2}}{2\sqrt2}\right|^2
 =\tfrac12+\tfrac{\sqrt3}{4}\sin\theta .\]
Only the moving component contributes to $01$. Its weight is one half, so the full mixture gives $\Pr(01)=1/4+(\sqrt3/8)\sin\theta$. The question in Chapter 1 asks whether the \textbf{first shell} reads zero. The stationary $00$ component contributes another quarter, giving
\[p_{\rm free}(t)=\Pr(00)+\Pr(01)=\tfrac12+\tfrac{\sqrt3}{8}\sin\theta .\]
This holds also at negative extents. Each preparation can arrive at zero along that same observable history.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Which correlations matter?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{The same turn in both trials}{bmch5s2}
\hypertarget{ch5s2}{}\label{ch5s2}
\kicker{CHAPTER 5}\topic{The same turn in both trials}
Turn the shells together by a unitary $W$ specified on four orthonormal inputs. The two outputs in each row are in the same order as their inputs.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-4\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.19988\usable}>{\raggedright\arraybackslash}p{0.39988\usable}>{\raggedright\arraybackslash}p{0.39988\usable}@{}}\toprule
\color{\accentname}\bfseries Inputs & \color{\accentname}\bfseries First output & \color{\accentname}\bfseries Second output\\\midrule
$b,\ c$ & $(a+i d)/\sqrt2$ & $(a-i d)/\sqrt2$\\\addlinespace[2.8pt]
$\psi,\ \psi^\perp$ & $(b+c)/\sqrt2$ & $(b-c)/\sqrt2$\\
\bottomrule\end{tabular}\par\endgroup
The new vectors form an orthonormal basis. The first two have zero shell exchange mean. The last two are even. The common recomputed whole mean is $1/2$, so the relative phase of the next act is $\phi=t\log3$.\par
The half-weight component $\chi=(b+c)/\sqrt2$ gives the first bit zero with probability one half. The $b$ and $c$ components now start with opposite relative phases. They also have opposite interior signs. The two reversals cancel. Each component gives the first bit zero with probability $(1+e\sin\phi)/2$.\par
For example, the $01$ amplitude for an initial $(a+i d)/\sqrt2$ with positive sign is $(e^{i\phi/2}+i e^{-i\phi/2})/2$. Its squared modulus is $(1+\sin\phi)/2$. Reversing either sign changes the sine term's sign. Reversing both restores it.\par
Adding the three terms gives the answer to our first question,
\boxeddisplay{\boxed{p_e(t)=\tfrac12+\tfrac e4\sin(t\log3)} .}
At $t_*=\pi/(2\log3)$ the difference is one half. Immediately after the turn it is zero. A receiver who knows only the preceding shell history must miss at least one quarter of probability in one of the forecasts at $t_*$.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Which correlations matter?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{What else agrees?}{bmch5s3}
\hypertarget{ch5s3}{}\label{ch5s3}
\kicker{CHAPTER 5}\topic{What else agrees?}
Write out the whole shell state after the turn and the subsequent contact. The opposite off-diagonal terms of the two lighter components cancel. We obtain
\[\sigma_e(t)=\tfrac12P_\chi+
  \tfrac{1+e\sin\phi}{4}P_{|01\rangle}
 +\tfrac{1-e\sin\phi}{4}P_{|10\rangle}.\]
On the first shell the diagonal entries are $p_e,1-p_e$. The second shell has them in reverse order. The \textbf{unordered} eigenvalues on each side agree between the trials. The name of the more probable outcome can still differ.\par
Each interior sign vector has individual marginals $I/2$. Tracing out the other complete system therefore gives a blank interior times the local shell state. The two separate composite states agree before the turn and at the turn. Later their spectra still agree. The global nonzero eigenvalues remain $1/2,1/4,1/4$ throughout. By \hyperlink{cite.bib-3}{III, Theorem~1.23} the total correlation across the two composites also agrees.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-2\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.5931\usable}>{\raggedright\arraybackslash}p{0.40666\usable}@{}}\toprule
\color{\accentname}\bfseries Information supplied & \color{\accentname}\bfseries Can it distinguish the pair?\\\midrule
Entire uninterrupted shell history & No\\\addlinespace[2.8pt]
Two individual composite states at the turn & No\\\addlinespace[2.8pt]
Whole exchange rate after the turn & No\\\addlinespace[2.8pt]
Global and local spectra throughout & No\\\addlinespace[2.8pt]
First-shell zero probability at $t_*$ after the turn & Yes\\
\bottomrule\end{tabular}\par\endgroup
This example is a test of the information in a record. It does not infer a hidden cause from a particular observed trajectory. We supplied both preparations, the interaction and the intervention, then calculated every entry.\par
The next question is whether we can specify \textbf{all} the missing information that future shell operations might require.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Which correlations matter?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{How to read the two tables}{bmch5s4}
\hypertarget{ch5s4}{}\label{ch5s4}
\kicker{CHAPTER 5}\topic{How to read the two tables}
Start with the first pairing before the turn. Sort the preparation by the sign of interior exchange. Keep the original probabilities in each pile. If the piles were separately rescaled to one, we would lose how often each sign occurred.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-8\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.2902\usable}>{\raggedright\arraybackslash}p{0.20956\usable}>{\raggedright\arraybackslash}p{0.20956\usable}>{\raggedright\arraybackslash}p{0.11278\usable}>{\raggedright\arraybackslash}p{0.1773\usable}@{}}\toprule
\color{\accentname}\bfseries Shell component & \color{\accentname}\bfseries Positive pile & \color{\accentname}\bfseries Negative pile & \color{\accentname}\bfseries Sum & \color{\accentname}\bfseries Difference\\\midrule
Moving & $1/2$ & $0$ & $1/2$ & $1/2$\\\addlinespace[2.8pt]
Double zero & $1/4$ & $0$ & $1/4$ & $1/4$\\\addlinespace[2.8pt]
Double one & $0$ & $1/4$ & $1/4$ & $-1/4$\\\addlinespace[2.8pt]
Total & $3/4$ & $1/4$ & $1$ & $1/2$\\
\bottomrule\end{tabular}\par\endgroup
For the second pairing the last two component rows exchange their signs in the difference column. The sum column stays exactly as it is. Even the total difference stays the same.\par
An ordinary reading of the shells uses only the sum. A joint operation can make the next rate depend on which entries contributed to the difference. The turn we used has a further surprise. It gives equal rates, yet the two sign groups rotate in opposite directions. Which component receives which rotation still matters.\par
\subhead{Beyond a list of alternatives}
For a general state use one matrix for each pile. Its diagonal entries give weights in a chosen basis. Off-diagonal entries retain the information needed when the receiver asks questions in another basis. We call these matrices tables because they play the same role as the two middle columns above.\par
This sorting is an aid to calculation. The receiver never has to open the interiors, observe a sign, or report the pile to which an individual trial belongs.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Which correlations matter?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{The complete record}{bmch5s5}
\hypertarget{ch5s5}{}\label{ch5s5}
\kicker{CHAPTER 5}\topic{The complete record}
Let $C$ be the finite space of the interiors and $H$ that of the shells. Fix Hermitian involutions $V$ on $C$ and $S$ on $H$. Both signs of $S$ must occur. Swaps are one example. Take any density $\rho$ on $C\otimes H$.\par
A \textbf{continuation} is a finite list with two kinds of steps.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-2\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.21142\usable}>{\raggedright\arraybackslash}p{0.78834\usable}@{}}\toprule
\color{\accentname}\bfseries Step & \color{\accentname}\bfseries Permission\\\midrule
Exchange & Choose an extent. Use $G=V\otimes S$ with its current unread mean.\\\addlinespace[2.8pt]
Shell operation & Apply any fixed completely positive trace-preserving map to $H$. Leave $C$ untouched.\\
\bottomrule\end{tabular}\par\endgroup
The shell map is a linear operation that preserves total probability and remains positive even when the shells are entangled with an untouched system. A fresh auxiliary left outside the shell cannot be consulted later.\par
End with any shell effect. The empty list is allowed. No change of matching, direct interior operation, selection by an outcome or feedback from a hidden result is allowed. Compare the very same list on each input.\par
With $P_\pm^V=(I\pm V)/2$, form the two positive matrices
\[R_\pm=\operatorname{Tr}_C[(P_\pm^V\otimes I)\rho(P_\pm^V\otimes I)] .\]
Their traces are the sign weights. Leave them unnormalised. Write $\sigma=R_++R_-$ and $D=R_+-R_-$.\par
\subhead{Theorem 1. Equality of all future shell readings}
Two preparations agree on every continuation and final effect exactly when they have the same $\sigma$ and their $D$ matrices agree up to one overall sign. Equivalently, they have the same unordered pair $\{R_+,R_-\}$.\par
This is minimality in the sense of \hyperlink{cite.bib-1}{I, Theorem~2.3}. Any sufficient record must distinguish different such pairs. This makes no claim about the physical size of a memory implementing that record.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Which correlations matter?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{Why the pair suffices}{bmch5s6}
\hypertarget{ch5s6}{}\label{ch5s6}
\kicker{CHAPTER 5}\topic{Why the pair suffices}
A shell operation $\mathcal E$ sends each table $R_\pm$ to $\mathcal E(R_\pm)$. The trace on the interiors removes the blocks between opposite signs. The shell operation leaves these blocks between opposite signs, so they cannot return to either table.\par
For an exchange the common mean is
\[s=\operatorname{Tr}(SD).\]
On the two interior sign spaces $G$ acts as $S$ and $-S$. The binary formula for $|s|<1$ thus updates the tables by
\[R_\pm\longmapsto W_\pm R_\pm W_\pm^*,\qquad
 W_\pm=\exp\!\left(\pm it\Delta(s)S/2\right).\]
At $|s|=1$ positivity confines the state to a single joint sign space. Leave both tables unchanged.\par
\plate{tables}\vspace{-3pt}\figcap{5}{One step of the update. The difference of the two tables sets a common rate. The two rotations use it with opposite signs. Their sum supplies the shell state.}
Swapping the names of the tables negates $s$. The gap changes sign, so the two updates exchange places as well. Either type of step respects the unordered pair. Induction on the length of the list gives a unique final sum and hence a unique probability for every final effect.\par
No sign is measured in this argument. Computing a separate gap on each sign-conditioned state would give another dynamics. The proof uses \textbf{one mean for both rotations}.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Which correlations matter?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{How to read an association}{bmch5s7}
\hypertarget{ch5s7}{}\label{ch5s7}
\kicker{CHAPTER 5}\topic{How to read an association}
We must now show that any two different records can be separated. The empty list with sufficiently many shell effects determines $\sigma$. It remains to probe $D$.\par
Choose one unit vector of each shell sign. On their plane let $Z$ agree with $S$, with eigenvalue $+1$ on the even vector and $-1$ on the odd vector. Let $X$ interchange the vectors and $J$ be the identity on the plane. Extend all three operators by zero outside it. Choose any Hermitian shell matrix $A$ with eigenvalues between minus one and one. Such a matrix is a \textbf{contraction}.\par
Use the two effects $E_\pm=(I\pm A)/2$. For each internal result prepare a corresponding plane state $\tau_\pm$ and then ignore the result. At a chosen $0<z<1$ the control is
\[\begin{aligned}
 \tau_\pm&=\tfrac12(J+\sqrt{1-z^2}\,X\pm z Z),\\
 \mathcal E_A(K)&=\operatorname{Tr}(E_+K)\tau_+
                   +\operatorname{Tr}(E_-K)\tau_- .
 \end{aligned}\]
This is a measure-and-prepare channel \cite{bib-15}. Both plane states have trace one and determinant zero, hence are pure. They have equal $X$ contrast and opposite $Z$ means.\par
\subhead{Realising the control}
Choose unit vectors $t_\pm$ for the two states. A ready space allows the isometry
\[v\longmapsto\sum_{\eta=\pm} t_\eta\otimes\sqrt{E_\eta}\,v
                                           \otimes|\eta\rangle .\]
It preserves inner products because the labels are orthogonal and the effects sum to the identity. Tracing the last two factors gives the required control. Use distinct input and output flags and the two acts of Chapter 3 to implement the isometry with the interiors as bystanders. The same construction realises the unitary $W$.\par
The next exchange sees the whole unread output. No trial has been selected.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Which correlations matter?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{Recovering all but one sign}{bmch5s8}
\hypertarget{ch5s8}{}\label{ch5s8}
\kicker{CHAPTER 5}\topic{Recovering all but one sign}
Set $a_A=\operatorname{Tr}(AD)$. Its magnitude is at most $\operatorname{Tr}R_++\operatorname{Tr}R_-=1$. Since $\operatorname{Tr}(S\tau_\pm)=\pm z$, the control gives $\operatorname{Tr}(S\mathcal E_A(K))=z\operatorname{Tr}(AK)$ on each table $K$. The common mean after the control is therefore $za_A$.\par
The off-diagonal entry of each plane table is real and equals $\sqrt{1-z^2}/2$ times the weight of that table. The two phase rotations have the same cosine. Adding the real parts and reading $(I+X)/2$ gives the probe law
\boxeddisplay{\boxed{2p_A-1=\sqrt{1-z^2}\,\cos\!\big(t\Delta(za_A)\big)} .}
Take $z=1/2$ and $t=1$. The largest absolute phase is $\log3<\pi$. The cosine decreases strictly over this positive range. The probability therefore determines $|a_A|$, including zero.\par
\subhead{Putting the relative signs back}
Choose a basis $A_i$ of the real space of Hermitian matrices, scaling each to be a contraction. Probe each $A_i$ and each half-sum $(A_i+A_j)/2$. Write $a_i=\operatorname{Tr}(A_i D)$. By linearity, $a_{(A_i+A_j)/2}=(a_i+a_j)/2$. Polarization also works with complex phases \cite{bib-16}. In the real case three magnitudes give the signed product,
\[2a_i a_j=4\bigl(a_{(A_i+A_j)/2}\bigr)^2-a_i^2-a_j^2 .\]
If one coordinate is nonzero, pick its sign. Its products now determine every other coordinate. If all vanish, $D=0$. The trace pairing on Hermitian matrices is nondegenerate, so the coordinates determine $D$ up to that first choice of sign.\par
This proves the converse and completes Theorem 1. In particular each inequivalent pair can be distinguished with at most one exchange following a suitable shell operation. Longer lists cannot distinguish anything further.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Which correlations matter?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{Which permissions did we use?}{bmch5s9}
\hypertarget{ch5s9}{}\label{ch5s9}
\kicker{CHAPTER 5}\topic{Which permissions did we use?}
Suppose we allow only unitary shell operations. Take $\sigma=I/\dim H$ and $D=r\sigma$, with both interior signs available. Each table is a multiple of the identity and remains so under every shell unitary and every exchange. Even different values of $|r|$ give identical answers. The preparation step in the probe is essential to the general conclusion.\par
Conversely, direct access to the interior signs would generally distinguish the two possible orderings of the tables. The word \emph{complete} refers to a particular class of questions a reader can ask.\par
\subhead{How many probes are needed?}
Assume that both signs of $V$ occur and that the shell state $\sigma$ is already known, of rank $k$. Allow all joint inputs with that marginal. Count only probes of the preceding form with $z=1/2$ and $t=1$. Each setting returns one exact probability on equivalent launches. Set $n=k^2$.\par
\subhead{Theorem 2. Optimal numbers of settings}
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-6\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.34363\usable}>{\raggedright\arraybackslash}p{0.21863\usable}>{\raggedright\arraybackslash}p{0.203\usable}>{\raggedright\arraybackslash}p{0.23425\usable}@{}}\toprule
\color{\accentname}\bfseries Rank of the known shell state & \color{\accentname}\bfseries Real coordinates & \color{\accentname}\bfseries Fixed in advance & \color{\accentname}\bfseries Chosen successively\\\midrule
$1$ & $1$ & $1$ & $1$\\\addlinespace[2.8pt]
$2$ & $4$ & $7$ & $4$\\\addlinespace[2.8pt]
$3$ & $9$ & $17$ & $9$\\\addlinespace[2.8pt]
$4$ & $16$ & $31$ & $16$\\\addlinespace[2.8pt]
$k$ & $n$ & $2n-1$ & $n$\\
\bottomrule\end{tabular}\par\endgroup
The counts are worst-case optima in this probe family. They exclude learning $\sigma$ and estimating a probability by repeated trials. The opening shell state has rank three. For its full compatible class the counts are seventeen and nine. Separating only the two candidates known in advance is much easier.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Which correlations matter?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{Settings fixed in advance}{bmch5s10}
\hypertarget{ch5s10}{}\label{ch5s10}
\kicker{CHAPTER 5}\topic{Settings fixed in advance}
The support of $\sigma$ is the space on which it has positive eigenvalues. Since $0\le R_\pm\le\sigma$, both tables live there. Conversely every Hermitian $D$ there with $-\sigma\le D\le\sigma$ is feasible. Attach $(\sigma\pm D)/2$ to two orthogonal unit interior vectors of the respective signs and add the two products. This gives a valid joint preparation.\par
In particular, a neighbourhood of zero in a real space of dimension $n=k^2$ is feasible. The probe recovers the absolute value of a real linear functional there. The fixed-setting problem is classical real phase retrieval \cite{bib-10}. Here is a direct proof on this state domain.\par
Choose a basis $B_0,\ldots,B_{n-1}$ of Hermitian contractions on the support, extended by zero. Write $b_j=\operatorname{Tr}(B_jD)$. For $0\le x\le1$ choose
\[A(x)=\frac1n\sum_{j=0}^{n-1}x^j B_j .\]
It is a contraction. The probability determines $(\sum_j b_j x^j)^2$. That polynomial has degree at most $2n-2$, so its values at $2n-1$ distinct points determine it. Two real polynomials with the same square agree up to a global sign, by factoring the difference of squares.\par
\subhead{Why one fewer can fail}
Split at most $2n-2$ settings into two sets of at most $n-1$ each. Choose nonzero Hermitian $M,N$ on the support annihilated in the trace pairing by the first and second sets respectively. For small $\lambda>0$, both $\lambda(M+N)$ and $\lambda(M-N)$ are feasible. Their measured magnitudes agree throughout, but they cannot be equal up to sign because neither $M$ nor $N$ vanishes.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Which correlations matter?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{Choosing a setting after a reading}{bmch5s11}
\hypertarget{ch5s11}{}\label{ch5s11}
\kicker{CHAPTER 5}\topic{Choosing a setting after a reading}
Charikar, Wu and Ye \cite{bib-17} study adaptive probes for coordinates of bounded bit length. Here the coordinates can vary continuously and the probabilities are exact. Probe in order until one magnitude $u=|b_i|$ is positive. Choose the overall sign convention so that $b_i=u$. Each earlier coordinate is known to be zero.\par
We can now afford to ask a one-sided question. For every remaining coordinate choose the contraction
\[A_j=\frac{B_i+(u/2)B_j}{1+u/2}.\]
Its expectation against $D$ in our convention is $(u+(u/2)b_j)/(1+u/2)$. Since $|b_j|\le1$, the numerator is at least $u/2$. The recovered magnitude is already the signed value. It determines $b_j$ in one setting.\par
For example, if the first nonzero coordinate is $1/2$, the next setting reads the magnitude of $(2+b_j)/5$. A magnitude of three tenths forces $b_j=-1/2$.\par
The search and the remaining probes together use $n$ settings. If every answer gives a zero coordinate we also finish in $n$.\par
\subhead{Why the count is sharp}
Follow any exact decision procedure on the input $D=0$. Fewer than $n$ probes on that path have a nonzero common null direction. A sufficiently small multiple of it is feasible. It produces the same first answer, hence the same next question and answer, all the way to the same decision. That decision cannot be correct for both inputs. This completes Theorem 2.\par
These are decisions \textbf{between preparations}. Within any one trial the control is fixed and no hidden result feeds back. A very small first nonzero coordinate can amplify error when we divide by it. Interpolation at many points can also be poorly conditioned. Exact setting counts alone do not settle sample sizes or experimental accuracy.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Which correlations matter?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{When can we replace the interiors?}{bmch5s12}
\hypertarget{ch5s12}{}\label{ch5s12}
\kicker{CHAPTER 5}\topic{When can we replace the interiors?}
Remove the interior pair from further contact. Supply a new pair with the same interior marginal, independent of the shells. This leaves the shell state $\sigma$ and the interior sign mean $r=\operatorname{Tr}D$ unchanged. The new difference table is $r\sigma$.\par
\subhead{Corollary 3. Exact replacement}
The replacement is invisible to every allowed continuation precisely when
\boxeddisplay{\boxed{D=r\sigma}\qquad\text{or equivalently}\qquad
         R_\pm=\tfrac{1\pm r}{2}\sigma .}
Indeed Theorem 1 permits also $D=-r\sigma$. Taking traces would then give $r=-r$, so both difference tables vanish. Any independent pair with that sign mean works. Laine, Piilo and Breuer \cite{bib-18} compare a joint state with the product of its marginals under one common unitary. Here the criterion tests every allowed continuation.\par
In words, both populated sign groups must have the same normalised shell state. The classical sign label is independent of the shells. Other interior information can remain strongly correlated with them.\par
For example, take orthonormal $u,v$ in the same positive interior sign space, and orthonormal shell vectors $x,y$. The vector
\[(u\otimes x+v\otimes y)/\sqrt2\]
has core and shell mutual information $2\log2$. Yet $D=\sigma$ and replacement cannot change any permitted forecast.\par
In the opening experiment, replace the interiors immediately after $W$. The shell state then commutes with $S$ and the new tables are proportional to it. The first-shell probability stays at one half. Keeping the original interiors instead gives three quarters or one quarter after a quarter-cycle. All three arrangements start the second contact with the same complete shell state.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Which correlations matter?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{How visible is a small error?}{bmch5s13}
\hypertarget{ch5s13}{}\label{ch5s13}
\kicker{CHAPTER 5}\topic{How visible is a small error?}
Let $L=D-r\sigma$ and $\epsilon=\|L\|_1/2$, where the trace norm sums singular values. If $\epsilon>0$, take $B=\operatorname{sign}(L)$, zero on the kernel, and
\[A=\tfrac12(B-\operatorname{Tr}(\sigma B)I).\]
This is a contraction. The fresh input has $a_A=0$. The retained input has $a_A=\operatorname{Tr}(BL)/2=\epsilon$. The probe law gives
\[p_{\rm fresh}-p_{\rm kept}
      =\sqrt{1-z^2}\,\sin^2\!\left(t\Delta(z\epsilon)/2\right).\]
At $t=\pi/\Delta(z\epsilon)$ the separation tends to one as $z$ tends to zero. The extent diverges. Childs and Young \cite{bib-21} study a different nonlinear evolution that also amplifies small differences. Even a small nonzero residual admits a comparison with nearly opposite predictions if the candidates are known and the required extent is available.\par
\subhead{A bounded experiment}
Now allow one common shell channel and one exchange with $|t|\le T$. Represent the record by a density $R_+\oplus R_-$ on a two-sign flag and the shells. Its difference from the fresh record is $(L/2)\oplus(-L/2)$. Their trace distance, half the trace norm of the difference, is $\epsilon$.\par
The channel cannot increase this distance. The exchange on the flag uses $\operatorname{diag}(1,-1)\otimes S$ and reproduces both table updates. By \hyperlink{cite.bib-3}{III, Proposition~2.3} every final probability differs by at most
\[\min\{1,e^T\sqrt{2\epsilon}\}.\]
For fixed $T$ the bound tends to zero with the residual. The two conclusions agree because the first experiment uses increasingly long acts. Neither estimate includes the cost of realising the channel or estimating the final probabilities.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Which correlations matter?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{When can a repeat certify replacement?}{bmch5s14}
\hypertarget{ch5s14}{}\label{ch5s14}
\kicker{CHAPTER 5}\topic{When can a repeat certify replacement?}
A causal break in the test of Pollock and colleagues \cite{bib-19} resets the accessible system. Here we keep the shells and replace the interiors. A known start can make one repeat decisive.\par
\subhead{Theorem 4. The repeat test}
Begin with $\Gamma\otimes\sigma_0$ across interiors and shells. Allow arbitrary correlations within each group. Let them exchange for extent $t$. On equivalent trials keep the interiors in one case and replace them by an independent pair of the same sign mean in the other.\par
Repeat the same exchange for extent $t$. The \textbf{complete shell states} at the end agree exactly when replacement at the intermediate point would have been invisible to every permitted continuation.\par
To see this, put $P_\pm^S=(I\pm S)/2$, $B=P_+^S\sigma_0P_-^S$, $r=\operatorname{Tr}(\Gamma V)$ and $s=r\operatorname{Tr}(S\sigma_0)$. For $|s|<1$ put $\phi=t\Delta(s)$. Initially the two tables are $(1\pm r)\sigma_0/2$. Their diagonal blocks in shell sign are fixed. The off-diagonal blocks become
\[P_+^S R_\pm(t)P_-^S=\tfrac{1\pm r}{2}e^{\pm i\phi}B.\]
Adding gives $m=\cos\phi+ir\sin\phi$. At fixed gap this is a two-point instance of the phase average in \cite{bib-20}. Subtracting gives $r\cos\phi+i\sin\phi$. Therefore $L_t=D_t-r\sigma_t$ has zero diagonal blocks and
\[P_+^S L_t P_-^S=i(1-r^2)\sin\phi\,B .\]
Pairing $L_t$ with a shell observable gives its covariance with the interior sign. The repeat will test whether this entire matrix of possible covariances vanishes.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Which correlations matter?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{Why the repeat works}{bmch5s15}
\hypertarget{ch5s15}{}\label{ch5s15}
\kicker{CHAPTER 5}\topic{Why the repeat works}
The kept case multiplies $B$ by $\cos(2\phi)+ir\sin(2\phi)$. In the fresh case the shell sign mean is unchanged, so the new gap agrees and the multiplier is $m^2$. Their difference is $-(1-r^2)\sin^2\phi$, as in \hyperlink{cite.bib-8}{VIII, Proposition~1.3}.\par
A Hermitian matrix with zero diagonal blocks and off-diagonal blocks $K,K^*$ has trace norm $2\|K\|_1$. Each singular value contributes two eigenvalues with opposite signs. Thus the trace distance after the repeat satisfies
\boxeddisplay{\boxed{d_{\rm repeat}=|\sin\phi|\,\epsilon_t},\qquad
 \epsilon_t=\tfrac12\|L_t\|_1=(1-r^2)|\sin\phi|\,\|B\|_1 .}
The distance is zero exactly when $\epsilon_t=0$, even at a zero of the sine. At $|s|=1$ both component signs are sharp and the two experiments stay fixed. Corollary 3 proves Theorem 4.\par
\plate{repeat}\vspace{-3pt}\figcap{6}{A repeat can be much less sensitive than the residual it detects. Here the interior sign mean is one half and the initial shell weights on the two signs are three quarters and one quarter, in a pure superposition.}
The break matters. In the plotted example $\|B\|_1=\sqrt3/4$. At $\phi=\pi$ the repeat distance is zero. If the first contact runs to $\phi=3\pi/2$ and we repeat that longer contact, the distance is $3\sqrt3/16$. Each comparison tests replacement at its own break.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Which correlations matter?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{Where the shortcut fails}{bmch5s16}
\hypertarget{ch5s16}{}\label{ch5s16}
\kicker{CHAPTER 5}\topic{Where the shortcut fails}
In the notation of the opening example begin instead with
\[\rho=\tfrac12(C_+\otimes P_b+C_-\otimes P_c).\]
Both shell vectors are even. Every uninterrupted repeat leaves the shell state unchanged, with or without independent replacement. Yet $r=0$ and $D=(P_b-P_c)/2$. The setting $A=P_b-P_c$ has magnitude one in the retained case and zero in the fresh case. A single controlled probe distinguishes them.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-2\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.39988\usable}>{\raggedright\arraybackslash}p{0.59988\usable}@{}}\toprule
\color{\accentname}\bfseries Known at launch & \color{\accentname}\bfseries What agreement after a repeat establishes\\\midrule
Independence between interiors and shells & Equality for every later continuation at the intermediate point, given full shell comparison and equal sign means\\\addlinespace[2.8pt]
Arbitrary joint state & Agreement on that particular repeat\\\addlinespace[2.8pt]
Only one shell effect compared & Agreement on that particular effect\\
\bottomrule\end{tabular}\par\endgroup
The first row concerns complete shell states on equivalent preparations. Trials used to test the repeat need not survive for another use. Near a zero of $\sin\phi$ the repeat distance vanishes quadratically while the residual can vanish linearly. A small experimental distance may offer much weaker evidence than exact equality.\par
\subhead{What we have learned}
One sign mean suffices for a known independent launch. Two associated shell tables suffice after any number of controlled contacts. After an independent launch, a repeat with full shell comparison can certify replacement at the tested break. Without that history even indefinitely many free repeats may miss a difference.\par
We finish the investigation by asking for a forecast a reader could check without seeing the two tables, or even knowing the sizes of the interiors.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Mathematics of Relational Organisation}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[1]{6. Can we predict an unseen reading?}{bmch6}
\hypertarget{ch6}{}\label{ch6}
\kicker{PART ONE\quad / \quad CHAPTER 6}\bigtitle{Can we predict an unseen reading?}
A good test of an explanation is to hide one answer from the person fitting it. Tell them how the preparations are related. Give them the other readings. Ask for a number before opening the last envelope.\par
There are two ways that test can fail. The data might leave several predictions possible. Or the promised relation between preparations might be missing. A clock gives useful examples of both.\par
\subhead{Did the trials have the same phase?}
Consider a three-position clock during its first sweep. Write $u$ for the squared sine of its phase. At a fixed phase its three probabilities are $(1-u)^2$, $2u(1-u)$ and $u^2$. Pool trials and call the observed probabilities $s,m,r$ in that order.\par
The mean of $u$ is $m/2+r$ and its mean square is $r$. Its variance is therefore $sr-m^2/4$. We can check for a common phase without knowing the rate of the clock, by \hyperlink{cite.bib-6}{VI, Theorem~5.6}.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-8\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37919\usable}>{\raggedright\arraybackslash}p{0.13781\usable}>{\raggedright\arraybackslash}p{0.15505\usable}>{\raggedright\arraybackslash}p{0.12057\usable}>{\raggedright\arraybackslash}p{0.20678\usable}@{}}\toprule
\color{\accentname}\bfseries Preparation & \color{\accentname}\bfseries Start & \color{\accentname}\bfseries Middle & \color{\accentname}\bfseries End & \color{\accentname}\bfseries Variance of $u$\\\midrule
All at half sweep & $1/4$ & $1/2$ & $1/4$ & $0$\\\addlinespace[2.8pt]
Half at each endpoint & $1/2$ & $0$ & $1/2$ & $1/4$\\
\bottomrule\end{tabular}\par\endgroup
Both preparations have mean $u=1/2$. Only the first can be treated as a single phase. The restriction to the first sweep also matters. If the clock has passed the turning point, two phases may have the same squared sine.\par
We have used the shape of the distribution to check a condition required for a subsequent forecast. In the shell problem we will use an extra setting to check a relation between forecasts.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Can we predict an unseen reading?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{A prediction from overlapping reports}{bmch6s1}
\hypertarget{ch6s1}{}\label{ch6s1}
\kicker{CHAPTER 6}\topic{A prediction from overlapping reports}
Sometimes a clock is useful even when a report leaves several observation times possible. Imagine that the clock and a two-position signal start together, travel on separate systems and are read according to the same unknown distribution of extents. Group the signal results by the clock position.\par
The three groups overlap in the times that can contribute. A stationary two-valued label, prepared in correlation with the two signal alternatives in calibration trials, lets the reader measure what each group weights. Testing the label in its original basis gives separate contributions. A test in the superposition basis gives their interference.\par
Under \hyperlink{cite.bib-6}{VI, Theorem~5.4} these measurements supply coefficients for two unknowns shared across the three reports. Two independent rows determine those unknowns. The remaining row gives a prediction. In particular \hyperlink{cite.bib-6}{VI, Theorem~5.5} proves independence for \textbf{any two} of the three rows under the following restrictions.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-2\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37085\usable}>{\raggedright\arraybackslash}p{0.62891\usable}@{}}\toprule
\color{\accentname}\bfseries Requirement & \color{\accentname}\bfseries Its use\\\midrule
At least two sampled extents, all inside the first clock sweep & The reports genuinely reweight the sample.\\\addlinespace[2.8pt]
Signal phase spread less than half a cycle & Opposing contributions cannot cancel the independence test.\\\addlinespace[2.8pt]
Same sampling law in calibration and signal trials & The measured coefficients transfer to the trial.\\\addlinespace[2.8pt]
Same nonzero calibration coherence & The interference reading supplies a common scale.\\
\bottomrule\end{tabular}\par\endgroup
The clock strengths, sampled extents and their probabilities can stay unknown. The idle label helps because a correlation was prepared and read. If a new sampling law were allowed for every row, there would be no reason for the calibrated equations to agree.\par
This illustrates a practical question to ask of a missing entry in any table. Which features of the apparatus have we kept common across the other entries?\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Can we predict an unseen reading?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{A distinction with no safety margin}{bmch6s2}
\hypertarget{ch6s2}{}\label{ch6s2}
\kicker{CHAPTER 6}\topic{A distinction with no safety margin}
Suppose two receivers take readings from a common source. A third bit, called the clock, might couple to the source or to the first receiver, the body. Record all three signs $b,l,z$. There are eight joint probabilities. Is the table compatible with source coupling?\par
In the response model of \hyperlink{cite.bib-8}{VIII, Theorem~5.7}, all hidden source parameters can be eliminated from this question. The resulting test includes boundary cases. For the body coupling of \hyperlink{cite.bib-8}{VIII, Proposition~5.6} with positive clock strength $\kappa$, the source model always fails the exact test. The response restrictions matter. With unrestricted responses we could use the body sign itself as a hidden label and draw the other two signs independently given that label.\par
Yet when the source signs are equally likely, \hyperlink{cite.bib-8}{VIII, Theorem~5.8} shows that a sequence of allowed source fits can approach the body table arbitrarily closely. Here is the obstruction when $J=\mathbb E[bl]$ is nonzero. Put $A=\mathbb E[bz]$ and $D=\mathbb E[lz]$, using $D$ locally for this number.\par
A source fit with first response $s'$ must obey $JA=(s')^2D$. A balanced body table has $A=\kappa$ and $D=\kappa J$. An exact fit would force $|s'|=1$, outside the permitted range. Approaching that endpoint is allowed. At $J=0$ the source constraint instead requires $A=0$.\par
The \textbf{total variation distance} of two tables is half the sum of their absolute entry differences. Equivalently, it is the greatest difference in probability assigned to an event. At balance the infimum of that distance over the source fits is zero. With nonzero bias a positive separation returns.\par
Exact exclusion alone can therefore give very little help to a reader estimating the table from finitely many trials.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Can we predict an unseen reading?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{What one calibration buys}{bmch6s3}
\hypertarget{ch6s3}{}\label{ch6s3}
\kicker{CHAPTER 6}\topic{What one calibration buys}
Keep a reference preparation with biased source signs. Measure receiver means $B_r,L_r$ there. In the balanced trial retain the \textbf{ratio} of the receiver responses. Individual response strengths need not be known.\par
For source coupling both reference means are proportional to the reference responses. The trial correlations $A_v,D_v$ with the clock are proportional to the trial responses. The common ratio forces
\[L_r A_v-B_r D_v=0 .\]
Take reference bias $4/5$ and receiver responses $1/2,3/4$ on both runs. Then $B_r=2/5$ and $L_r=3/5$. The following entries come from \hyperlink{cite.bib-8}{VIII, Proposition~5.9}.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-6\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37724\usable}>{\raggedright\arraybackslash}p{0.16969\usable}>{\raggedright\arraybackslash}p{0.15082\usable}>{\raggedright\arraybackslash}p{0.30177\usable}@{}}\toprule
\color{\accentname}\bfseries Clock coupled to & \color{\accentname}\bfseries $A_v$ & \color{\accentname}\bfseries $D_v$ & \color{\accentname}\bfseries $L_rA_v-B_rD_v$\\\midrule
Source, response $4/5$ & $2/5$ & $3/5$ & $0$\\\addlinespace[2.8pt]
Body, response $2/5$ & $2/5$ & $3/20$ & $9/50$\\
\bottomrule\end{tabular}\par\endgroup
With the reference means and response ratio held fixed, the least total variation distance from this body trial to a permitted source trial is $9/100$. If $A_v$ is also held fixed, it rises to $9/40$.\par
Why the first number? An error of total variation $\delta$ changes each sign moment by at most $2\delta$. The displayed combination can therefore change by at most $2\delta$ because the two reference magnitudes sum to one. Removing $9/50$ costs at least $9/100$. The source construction in the cited proof reaches the bound.\par
The reference supplies the common constraint. We now give our own shell reader that advantage by specifying all four settings and one common preparation in advance.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Can we predict an unseen reading?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{Three readings for a fourth}{bmch6s4}
\hypertarget{ch6s4}{}\label{ch6s4}
\kicker{CHAPTER 6}\topic{Three readings for a fourth}
Prepare equivalent trials. Fix the probes of Chapter 5 at $z=1/2$ and extent one. Choose two Hermitian contractions $A,B$ on the shells. The other two settings are $M_+=(A+B)/2$ and $M_-=(A-B)/2$. Withhold the result for $M_-$.\par
Convert each reported probability to a squared reading,
\[Q(A)=\left[2\tanh\!\left(\tfrac12\arccos
            \frac{2p_A-1}{\sqrt3/2}\right)\right]^2 .\]
The probe law proves $Q(A)=[\operatorname{Tr}(AD)]^2$. The parallelogram identity gives the missing square directly,
\boxeddisplay{\boxed{Q(M_-)=\tfrac12[Q(A)+Q(B)]-Q(M_+)} .}
To obtain the probability at the withheld setting, substitute $Q=Q(M_-)$ into
\[p(Q)=\tfrac12\left[1+\tfrac{\sqrt3}{2}\cos
                         \big(\Delta(\sqrt Q/2)\big)\right].\]
No rate is fitted at the missing setting. The whole forecast uses just three probabilities and the specified relation between the controls.\par
\subhead{A check with imperfect data}
Intersect each probability interval with the attainable interval $[p(1),p(0)]$. Invert the endpoints in reverse order. For the lower forecast use the lower bounds of $Q(A),Q(B)$ and the upper bound of $Q(M_+)$. Reverse these choices for the upper forecast. Intersect with $[0,1]$ and apply the decreasing function $p$.\par
An empty intersection rules out the joint assumptions at those error bounds. A nonempty interval need not mean the reports fit a common state. For example, if the first two squares are both $1/4$, the half-sum square can only be $0$ or $1/4$. Reporting $1/8$ would still leave $1/8$ for the missing square.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Can we predict an unseen reading?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{How much accuracy does the forecast need?}{bmch6s5}
\hypertarget{ch6s5}{}\label{ch6s5}
\kicker{CHAPTER 6}\topic{How much accuracy does the forecast need?}
There is a useful advantage to predicting the missing \textbf{square} directly. Trying to choose the sign of a very small coordinate can be unstable. The fourth probability has a uniform error bound, including when any of the coordinates vanish.\par
Suppose the first three probability estimates each have absolute error at most $\eta$. Clip each to the permitted probability interval before inversion. After forming the predicted square, clip it to $[0,1]$. These operations cannot increase error relative to a permitted value.\par
\subhead{A bound valid over the whole range}
Put $x=\sqrt Q$ and $u=\Delta(x/2)$. For $0<x\le1$ differentiate the probability function of the preceding section,
\[|p'(Q)|=\frac{\sqrt3}{8}\cdot\frac{\sin u}{u}
                        \cdot\frac{u}{x}\cdot\frac{1}{1-x^2/4}.\]
The first ratio decreases from one to $\sin(\log3)/\log3$. The second increases from one to $\log3$, since $u$ has increasing derivative and vanishes at zero. The last factor lies between one and four thirds. Taking continuous limits at zero gives, throughout,
\[m=\frac{\sqrt3}{8}\frac{\sin(\log3)}{\log3}
   \ \le\ |p'(Q)|\ \le\
 M=\frac{\sqrt3}{6}\log3 .\]
Each inverted square is within $\eta/m$ of its true value. The absolute coefficients in the forecast sum to two. Returning to probability therefore gives a worst-case error of at most $2M\eta/m<3.615\eta$ for positive $\eta$.\par
If each input is within half a percentage point, the predicted probability is within 1.81 percentage points. A separate experimental uncertainty on the withheld reading must be added when testing agreement. This estimate assumes the controls and common preparation are as specified.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Can we predict an unseen reading?}\renewcommand{\division}{What a Record Leaves Open}
\pdfbookmark[2]{Open the last envelope}{bmch6s6}
\hypertarget{ch6s6}{}\label{ch6s6}
\kicker{CHAPTER 6}\topic{Open the last envelope}
Return to the pair of preparations just before the turn in Chapter 1. On new trials use $A=P_\psi$ and $B=P_b-P_c$. These probes replace the earlier unitary experiment. The association readings are $1/2$ and $e/2$. The individual magnitudes therefore agree.\par
Here are the three probabilities available to the reader, rounded to six places. For a moment cover the lower table.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-6\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.30757\usable}>{\raggedright\arraybackslash}p{0.23065\usable}>{\raggedright\arraybackslash}p{0.23065\usable}>{\raggedright\arraybackslash}p{0.23065\usable}@{}}\toprule
\color{\accentname}\bfseries Pairing & \color{\accentname}\bfseries Setting $A$ & \color{\accentname}\bfseries Setting $B$ & \color{\accentname}\bfseries Half-sum\\\midrule
First & $0.877735$ & $0.877735$ & $0.877735$\\\addlinespace[2.8pt]
Second & $0.877735$ & $0.877735$ & $0.933013$\\
\bottomrule\end{tabular}\par\endgroup
The first number is $p(1/4)$, the second $p(0)$. For the first pairing the half-sum already accounts for the whole available square. For the second it accounts for none.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-4\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.19988\usable}>{\raggedright\arraybackslash}p{0.50757\usable}>{\raggedright\arraybackslash}p{0.29219\usable}@{}}\toprule
\color{\accentname}\bfseries Pairing & \color{\accentname}\bfseries Forecast square for the half-difference & \color{\accentname}\bfseries Forecast probability\\\midrule
First & $0$ & $0.933013$\\\addlinespace[2.8pt]
Second & $1/4$ & $0.877735$\\
\bottomrule\end{tabular}\par\endgroup
Opening the envelope means computing the fourth experiment independently. The half-difference reads $(1-e)/4$ against $D$, which gives exactly those two squares. The accompanying calculation also evolves the full sixteen-dimensional states and tests the final effects directly.\par
Even allowing an error of $0.005$ around each unrounded input probability, the interval calculation keeps the forecasts apart. Rounding outwards gives $[0.9233,0.9331]$ for the first and $[0.8727,0.8880]$ for the second.\par
The opening question concerned two histories that no uninterrupted shell test could tell apart. A common turn separated them. We now know which association made that possible, how to keep exactly the information future interventions need, and how to use it to predict a reading before making it.\par
\closing{A record is adequate when every preparation still compatible with it gives the same answer to the question we intend to ask.}
\clearpage\pdfbookmark[0]{Part Two. A Guide to the Framework}{part1}
\clearpage
\renewcommand{\accentname}{clay}\renewcommand{\running}{Mathematics of Relational Organisation}\renewcommand{\division}{A Guide to the Framework}
\pdfbookmark[1]{7. A map of the study}{bmch7}
\hypertarget{ch7}{}\label{ch7}
\kicker{PART TWO\quad / \quad CHAPTER 7}\bigtitle{A map of the study}
Put two people at the ends of a table. Each writes down the colour of a light. At the end of the day each sheet says red half the time. One person asks whether the lights always agreed. The other asks which light changed first.\par
The sheets lost two different relations. To settle agreement, pair the entries by trial. To settle order, retain information within a trial as well. To predict what will happen when a wire is disconnected, even a complete list of previous flashes may be inadequate. We need to know something about the permitted connections and what disconnecting one does.\par
Those three questions provide a way into the wider study. You can read this part independently of the proofs in Part One.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-4\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.38877\usable}>{\raggedright\arraybackslash}p{0.20358\usable}>{\raggedright\arraybackslash}p{0.40729\usable}@{}}\toprule
\color{\accentname}\bfseries If your question is about & \color{\accentname}\bfseries Begin here & \color{\accentname}\bfseries Continue with\\\midrule
What the present can prove about history & Chapter 8 & Records in Chapter 11\\\addlinespace[2.8pt]
Where a numerical cost comes from & Chapter 9 & Motion in Chapter 10\\\addlinespace[2.8pt]
What an observer can actually read & Chapter 11 & Clocks in Chapter 13\\\addlinespace[2.8pt]
How a group holds together or comes apart & Chapter 12 & Matter in Chapter 14\\\addlinespace[2.8pt]
Why the same encounter has several readings & Chapter 15 & Comparisons in Chapter 16\\
\bottomrule\end{tabular}\par\endgroup
Chapters 8 to 15 each open a different source book. The result names in the text give a short route to the supporting arguments. The eight books are both sources for this account and extensions of it. A reader can follow one problem across several books without mastering every preceding example.\par
The remainder of this chapter gives the shared vocabulary, identifies the assumptions and suggests six ways to read across the books.\par
\clearpage
\renewcommand{\accentname}{clay}\renewcommand{\running}{A map of the study}\renewcommand{\division}{A Guide to the Framework}
\pdfbookmark[2]{A small vocabulary}{bmch7s1}
\hypertarget{ch7s1}{}\label{ch7s1}
\kicker{CHAPTER 7}\topic{A small vocabulary}
\textbf{Distinction.} A question with alternatives that can be told apart. A light being on or off is one. Specifying which pairs of lights agree gives a relational distinction.\par
\textbf{State.} The rule assigning probabilities to the tests in a given description. Restrict the available tests and a smaller state can suffice. Several complete preparations may share that restricted state.\par
\textbf{Stage and family.} The stage specifies all the mathematical tests currently in play. A family is an algebra of tests within it. In a finite matrix description we can add tests, multiply them and take adjoints. Products need not themselves be yes-or-no tests.\par
\textbf{Cut.} A choice of what counts as a part. It determines which readings are local and which require access to a joint system. A partition of a list of places and a tensor decomposition of a space are different data.\par
\textbf{Reference cost.} How far the weights of a family depart from its own equal-weight reference, measured by relative entropy. It is dimensionless. Interpreting it as energy requires another relation.\par
\textbf{Native act.} A selected family changes the state using a generator calculated from that family's current weights. A later act uses the state it receives. Its extent measures the amount of action along that rule.\par
\textbf{Record.} What a receiver can retain and use. The \textbf{fibre} of a record is the set of all possibilities giving that record. A requested answer is recoverable exactly when it is constant on each such set.\par
\textbf{Calibration.} Evidence or an assumption that carries a relation from one preparation or instrument to another. For example, a fixed response ratio can allow a new pair of readings to be checked against an earlier reference.\par
\clearpage
\renewcommand{\accentname}{clay}\renewcommand{\running}{A map of the study}\renewcommand{\division}{A Guide to the Framework}
\pdfbookmark[2]{What is given and what follows}{bmch7s2}
\hypertarget{ch7s2}{}\label{ch7s2}
\kicker{CHAPTER 7}\topic{What is given and what follows}
Use the following table as a check on any claim in the study. Start in the left column, read across and ask whether the last column contains something the proposed interpretation needs.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-4\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.29858\usable}>{\raggedright\arraybackslash}p{0.36352\usable}>{\raggedright\arraybackslash}p{0.33754\usable}@{}}\toprule
\color{\accentname}\bfseries Supplied in the model & \color{\accentname}\bfseries What can be derived & \color{\accentname}\bfseries Further choice or evidence\\\midrule
Allowed histories and a record & Which past or future answers are settled & Why these histories are admissible\\\addlinespace[2.8pt]
Test algebra and state & A reference cost, restricted states and correlations & Which tests a particular receiver can build\\\addlinespace[2.8pt]
Acting families, weights and extents & Motion, invariants and accessible ranges & Selection of the next act\\\addlinespace[2.8pt]
Ready systems and a recording protocol & A joint law, disturbance and required capacity & The source of fresh resources\\\addlinespace[2.8pt]
A contact menu and a grouping into parts & Protected sectors and possible conversions & Which grouping describes a given observation\\\addlinespace[2.8pt]
A clock and a comparison procedure & Conditional rates and forecast tests & A common unit of physical duration\\\addlinespace[2.8pt]
A matched exchange and calibrated readings & Approach, signed response and oscillation & Geometry, units and empirical identification\\
\bottomrule\end{tabular}\par\endgroup
\subhead{How the claims fit together}
An organisation can change its state while some readings remain fixed. It can keep every additive total and lose the ability to reach a particular arrangement. It can make a reliable record at the expense of a future operation. And a single exchange can move several readings in different ways.\par
In each case first say what the reader is allowed to change. Then look for two preparations that agree on the proposed record and disagree on the target. When no such pair exists, look for the shortest explanation or the smallest record that suffices. This is the common method behind the eight books.\par
\clearpage
\renewcommand{\accentname}{clay}\renewcommand{\running}{A map of the study}\renewcommand{\division}{A Guide to the Framework}
\pdfbookmark[2]{Six connections across the books}{bmch7s3}
\hypertarget{ch7s3}{}\label{ch7s3}
\kicker{CHAPTER 7}\topic{Six connections across the books}
\textbf{When can an idle system matter?} An untouched factor outside a local rule can be ignored in \hyperlink{cite.bib-4}{IV, Theorem~5.1}. An empty source block that enters the next unread mean in \hyperlink{cite.bib-7}{VII, Theorem~6.5} can decide the rate. Check which test acts on the supposedly idle part.\par
\textbf{When is a total enough?} In \hyperlink{cite.bib-8}{VIII, Proposition~1.2} one absolute overlap suffices for the uninterrupted comparison from an independent launch. In \hyperlink{cite.bib-8}{VIII, Construction~4.4} the total correlation misses even that overlap. Ask which observation pairs the entries that matter to the act.\par
\textbf{When can a state-dependent rule run a fixed device?} The isometries of \hyperlink{cite.bib-4}{IV, Proposition~4.3} and the source control in \hyperlink{cite.bib-8}{VIII, Theorem~5.1} keep a common mean on a prepared set of inputs. The local construction in \hyperlink{cite.bib-6}{VI, Proposition~4.2} uses a symmetry and a blank auxiliary. Look for the resource that keeps the control reproducible.\par
\textbf{Which exchange is meant?} The return comparison of \hyperlink{cite.bib-1}{I, Theorem~6.1} exchanges recorded values. The locality result of \hyperlink{cite.bib-3}{III, Theorem~4.10} identifies a pair algebra. The complete fold of \hyperlink{cite.bib-7}{VII, Corollary~2.2} is selected through invariance inside a specified commutant. Each has its own hypotheses.\par
\textbf{What tells us whether a partner returned?} In \hyperlink{cite.bib-5}{V, Proposition~3.7} fresh contacts contract contrast. Compare \hyperlink{cite.bib-7}{VII, Proposition~6.4} with \hyperlink{cite.bib-7}{VII, Theorem~6.5} before inferring renewal from a survival curve. The clock and the event being counted can change the inference.\par
\textbf{Which extreme helps?} The fastest motion of \hyperlink{cite.bib-3}{III, Theorem~5.6} and shortest copy of \hyperlink{cite.bib-4}{IV, Proposition~4.5} use interior weights. The same copy requires a sharp ready pointer. The resource being optimised decides which extreme is useful.\par
\clearpage
\renewcommand{\accentname}{clay}\renewcommand{\running}{Mathematics of Relational Organisation}\renewcommand{\division}{A Guide to the Framework}
\pdfbookmark[1]{8. Hidden histories}{bmch8}
\hypertarget{ch8}{}\label{ch8}
\kicker{PART TWO\quad / \quad CHAPTER 8}\bigtitle{Hidden histories}
\textbf{Source I, \emph{What Present Relations Determine}.} How much history can a present relation carry? Begin with a smaller question. If the names of all forms can be exchanged freely, how can two forms determine a third?\par
Supply a deterministic answer for every ordered pair. Require every renaming to carry the answer along with the inputs. Also require that changing either input can matter somewhere. Under these conditions \hyperlink{cite.bib-1}{I, Theorem~3.1} forces exactly three forms and the following response.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-6\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.26403\usable}>{\raggedright\arraybackslash}p{0.24516\usable}>{\raggedright\arraybackslash}p{0.24516\usable}>{\raggedright\arraybackslash}p{0.24516\usable}@{}}\toprule
\color{\accentname}\bfseries First input & \color{\accentname}\bfseries Second red & \color{\accentname}\bfseries Second blue & \color{\accentname}\bfseries Second gold\\\midrule
Red & Red & Gold & Blue\\\addlinespace[2.8pt]
Blue & Gold & Blue & Red\\\addlinespace[2.8pt]
Gold & Blue & Red & Gold\\
\bottomrule\end{tabular}\par\endgroup
For two different inputs a renaming that fixes them can permute the remaining forms. If there are at least two others, none of those others can be singled out. Choosing the first or second input uniformly would make the other position irrelevant. Three forms leave exactly one alternative. With only two forms the equal and unequal choices can depend on at most one argument, even allowing reversal of the labels.\par
Name the forms zero, one and two. The response is the negative of the sum, read modulo three. The notation records a symmetry that the question has already forced.\par
\subhead{What does a return require?}
A form can remain unchanged through arbitrarily many silent steps. To recognise a return, compare the new form with the form held before the preceding change. The previous step alone may say nothing about it.\par
For a finite stage and bijective predecessors, \hyperlink{cite.bib-1}{I, Theorem~4.2} turns agreement of all such backward witnesses into a finite certificate on the present states. One verifies that each possible predecessor either supplies the required answer at a change or passes the obligation back across a silent step. The finiteness and route assumptions enter the proof.\par
\clearpage
\renewcommand{\accentname}{clay}\renewcommand{\running}{Hidden histories}\renewcommand{\division}{A Guide to the Framework}
\pdfbookmark[2]{Remembering and forecasting}{bmch8s1}
\hypertarget{ch8s1}{}\label{ch8s1}
\kicker{CHAPTER 8}\topic{Remembering and forecasting}
An observer has the same complete present and the same directed counts in four experiments. What differs is the allowed pair of hidden routes. The letters below are the route labels of \hyperlink{cite.bib-1}{I, Theorem~8.2}.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-4\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.29813\usable}>{\raggedright\arraybackslash}p{0.33321\usable}>{\raggedright\arraybackslash}p{0.3683\usable}@{}}\toprule
\color{\accentname}\bfseries Permitted routes & \color{\accentname}\bfseries Current return settled & \color{\accentname}\bfseries Next attempt settled\\\midrule
A and B & Yes & Yes\\\addlinespace[2.8pt]
F and G & Yes & No\\\addlinespace[2.8pt]
A and C & No & Yes\\\addlinespace[2.8pt]
G and D & No & No\\
\bottomrule\end{tabular}\par\endgroup
Either answer can be available without the other. Increase the demand from one attempt to \textbf{every} future length, and a remarkable constraint appears. For finite permutations with all words allowed, the present observation and the length, including zero, can determine the held form at every horizon only if that observation also settles the current return on the live domain. See \hyperlink{cite.bib-1}{I, Corollary~8.4}.\par
Why can a prediction requirement reach backwards? A permutation on a finite set eventually cycles. Repeating it enough times implements its inverse. The proof uses this finite structure to compare compatible backward routes, then identifies the earlier change.\par
\subhead{Two ways of paying for a memory}
In the linear model of \hyperlink{cite.bib-1}{I, Theorem~5.5} let $r$ be the first depth at which the required observation rows close under the predecessor rule. The minimum rank is zero at depth one, one at depth two and the full $r$ from depth three onward. Arbitrary decoding after the linear measurements cannot remove this jump.\par
In \hyperlink{cite.bib-1}{I, Theorem~6.1} the resource is instead a pair of exterior values. With the stated live return rules, additivity and a nontrivial distinction, reliable comparison forces them to exchange roles. \hyperlink{cite.bib-1}{I, Example~6.2} shows why the additivity hypothesis matters. This exchange of values is a fact about memory. Chapter 10 treats a different exchange, acting on matched matrix factors.\par
\clearpage
\renewcommand{\accentname}{clay}\renewcommand{\running}{Mathematics of Relational Organisation}\renewcommand{\division}{A Guide to the Framework}
\pdfbookmark[1]{9. Tests and their references}{bmch9}
\hypertarget{ch9}{}\label{ch9}
\kicker{PART TWO\quad / \quad CHAPTER 9}\bigtitle{Tests and their references}
\textbf{Source II, \emph{Distinctions in Relation}.} Think of a building with four rooms. A report says only whether the visitor is in the first room or somewhere in the other three. Uniform use of the rooms gives probabilities one quarter and three quarters. Uniform use of the two report labels gives halves.\par
Both references are natural for their own questions. Confusing them can make a coarse report appear to have created information.\par
In the matrix treatment each finite test algebra splits into full matrix blocks. Its own trace counts a minimal projection once in its own block. When that projection is viewed in a larger algebra, the number of places it occupies is called its \textbf{room}. The report above has rooms one and three. Its cost at building-wide uniformity is
\[\tfrac14\log(1/2)+\tfrac34\log(3/2)
                      \simeq 0.130812 .\]
The finer uniform description has cost zero. The references explain the difference.\par
\subhead{Following an inclusion through several levels}
A Bratteli diagram records which smaller blocks occur in which larger ones and with what multiplicities. It lets a reader calculate the rooms without choosing a state. Start with \hyperlink{cite.bib-2}{II, Proposition~3.2} and \hyperlink{cite.bib-2}{II, Theorem~3.3} for the conversion of traces and the least-cost state consistent with a report.\par
For three nested levels \hyperlink{cite.bib-2}{II, Theorem~3.4} tracks the correction required when passing through the middle level. The relevant equalities of rooms across linked blocks decide when the excess cost adds without correction. The failure in \hyperlink{cite.bib-2}{II, Example~3.5} is worth reading alongside the formula.\par
For a single inclusion, \hyperlink{cite.bib-2}{II, Theorem~3.6} gives an exact test for the internal-unitary monotonicity property. Rooms must be constant on each connected component of the inclusion graph. Disconnected components can have different constants. This local condition is easy to overlook in examples containing just one full matrix block.\par
\clearpage
\renewcommand{\accentname}{clay}\renewcommand{\running}{Tests and their references}\renewcommand{\division}{A Guide to the Framework}
\pdfbookmark[2]{How reliable is a counter?}{bmch9s1}
\hypertarget{ch9s1}{}\label{ch9s1}
\kicker{CHAPTER 9}\topic{How reliable is a counter?}
Imagine a counter with four named positions and a separate receiver. Whenever a listed position occurs, the receiver reports it correctly. Does a report of position two guarantee that the counter occupied position two?\par
It can fail because there are states outside the named list. In the cyclic native counters of \hyperlink{cite.bib-2}{II, Proposition~6.23} each perfect conditional report also occurs with positive probability outside the list. The direction of the condition matters.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-2\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.30757\usable}>{\raggedright\arraybackslash}p{0.69219\usable}@{}}\toprule
\color{\accentname}\bfseries Named positions & \color{\accentname}\bfseries Least number of distinct positive levels needed in one block\\\midrule
Two & Three\\\addlinespace[2.8pt]
Four & Seven\\\addlinespace[2.8pt]
Eight & Fifteen\\
\bottomrule\end{tabular}\par\endgroup
The sharp general requirement is $2N-1$ for $N$ cyclic positions in this registration problem. \hyperlink{cite.bib-2}{II, Corollary~6.24} gives the stronger spectral test involving the tick. The count alone does not certify a particular spectrum. \hyperlink{cite.bib-2}{II, Proposition~6.25} bounds the reverse conditional probability strictly below one. A longer list is therefore a different resource from a more legible single report.\par
\subhead{Comparing two families}
The other route through this book starts from all joint readings of two families. How small can their interfaces be while preserving those readings? \hyperlink{cite.bib-2}{II, Corollary~4.3} identifies the least pair. The interface can change abruptly when two spectral levels coincide, as \hyperlink{cite.bib-2}{II, Example~4.4} illustrates.\par
For a quantitative comparison, send a reading to the other family and back using the state-weighted inner product called the KMS inner product. The normalised one-way maps are completely copositive. Transposing the appropriate side gives complete positivity. The round trip measures the contrast retained by the comparison.\par
See \hyperlink{cite.bib-2}{II, Theorem~4.6} through \hyperlink{cite.bib-2}{II, Theorem~4.8} for the construction, independence of faithful trace reweighting and the operator-order increase of the round trip under enlargement of the receiver. Chapter 12 follows what happens when that comparison is repeated.\par
\clearpage
\renewcommand{\accentname}{clay}\renewcommand{\running}{Mathematics of Relational Organisation}\renewcommand{\division}{A Guide to the Framework}
\pdfbookmark[1]{10. How far can a state move?}{bmch10}
\hypertarget{ch10}{}\label{ch10}
\kicker{PART TWO\quad / \quad CHAPTER 10}\bigtitle{How far can a state move?}
\textbf{Source III, \emph{Native Dynamics and Reachability}.} Picture a two-level state with weights three quarters and one quarter. Can we put the larger weight on a different direction? Can we give both directions equal weight?\par
If every binary family is available on the full matrix stage, a finite sequence can reach every state with the same eigenvalues. The larger weight can be moved to any chosen direction. Equal probabilities in one chosen basis are also possible. A completely blank state would have two equal eigenvalues and lies outside this orbit.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-2\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37693\usable}>{\raggedright\arraybackslash}p{0.62283\usable}@{}}\toprule
\color{\accentname}\bfseries Question & \color{\accentname}\bfseries Result\\\midrule
Can the target be reached? & Compare spectra, including multiplicities.\\\addlinespace[2.8pt]
How many binary acts suffice in dimension $d$? & At most $2(d-1)$. For a pure input at most two.\\\addlinespace[2.8pt]
How small can total absolute extent be for distinct pure states? & The angle between the rays divided by maximum speed is an infimum. Every finite word takes more.\\
\bottomrule\end{tabular}\par\endgroup
Start with \hyperlink{cite.bib-3}{III, Theorem~5.2}, then compare \hyperlink{cite.bib-3}{III, Theorem~5.6} and \hyperlink{cite.bib-3}{III, Theorem~5.7}. Exact endpoints are possible even for sequences approaching the infimum. There is no last, fastest finite sequence.\par
\subhead{When several families move together}
One family's act may change another family's rank. The logarithm of a newly occupied weight diverges as that weight approaches zero. The proof of \hyperlink{cite.bib-3}{III, Theorem~2.2} places the logarithm beside an amplitude that vanishes with the weight. For a rectangular amplitude $B$ the expression $i\log_+(BB^*)B$ extends continuously at rank loss.\par
The resulting comparison estimate gives uniqueness and a global solution for the specified weighted list. \hyperlink{cite.bib-3}{III, Proposition~2.3} controls the effect of an initial state error with a square-root bound without a lower cutoff on positive eigenvalues. This is why the stability estimate in Part One can include nearly empty sign sectors.\par
\clearpage
\renewcommand{\accentname}{clay}\renewcommand{\running}{How far can a state move?}\renewcommand{\division}{A Guide to the Framework}
\pdfbookmark[2]{What can force an exchange?}{bmch10s1}
\hypertarget{ch10s1}{}\label{ch10s1}
\kicker{CHAPTER 10}\topic{What can force an exchange?}
Suppose matched parts have been supplied. Change the basis in all of them together. Require each acting observable to be invariant under every such change. Give the acting families positive constant weights.\par
Now impose a test of locality. Compare all strictly positive preparations on the full tensor stage. If two have the same pair states touching a given part, every reading on that part must have the same immediate rate in both. By \hyperlink{cite.bib-3}{III, Theorem~4.10} this is equivalent to every nonscalar acting family being the binary algebra of an exchange of one matched pair.\par
The locality requirement is about \textbf{immediate} rates. Later contacts can carry in information from farther away. The theorem starts with matched factors. \hyperlink{cite.bib-3}{III, Theorem~4.3} explains an obstruction to selecting a tensor cut from the state alone.\par
\subhead{What can a choice change?}
A prescribed autonomous equation can have a unique continuation. The initial state may still admit many possible equations. Even a complete numerical account of the costs along one run may leave its future readings ambiguous.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-4\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.27648\usable}>{\raggedright\arraybackslash}p{0.55307\usable}>{\raggedright\arraybackslash}p{0.17009\usable}@{}}\toprule
\color{\accentname}\bfseries What is held fixed & \color{\accentname}\bfseries What can still vary & \color{\accentname}\bfseries Read\\\midrule
One scalar cost & Rotation or changing eigenvalues & \hyperlink{cite.bib-3}{III,~3.7}\\\addlinespace[2.8pt]
Starting state, extent and scalar histories & A joint probability differs by $8/11$ & \hyperlink{cite.bib-3}{III,~4.14} (§4.9)\\\addlinespace[2.8pt]
Present data admitting several acts & The designated next reading & \hyperlink{cite.bib-3}{III,~6.1}\\\addlinespace[2.8pt]
A product state and a supplied cut & Available acts can vary. A generator selected covariantly from just these data leaves the state fixed. & \hyperlink{cite.bib-3}{III,~6.6}\\
\bottomrule\end{tabular}\par\endgroup
The examples differ in what the comparison allows to change. In Part One the acting exchange and the later operation are fixed across the two preparations. There the ambiguity is already present in how the systems are paired. Distinguishing these cases tells a reader whether to ask for an additional reading or for a specification of the next operation.\par
\clearpage
\renewcommand{\accentname}{clay}\renewcommand{\running}{Mathematics of Relational Organisation}\renewcommand{\division}{A Guide to the Framework}
\pdfbookmark[1]{11. What a receiver can learn}{bmch11}
\hypertarget{ch11}{}\label{ch11}
\kicker{PART TWO\quad / \quad CHAPTER 11}\bigtitle{What a receiver can learn}
\textbf{Source IV, \emph{Records and Prediction}.} You are given two yes-or-no readings, each true half the time. You may want the probability that both are true on the same trial. For compatible classical bits the answer ranges from zero to one half. Perfectly opposite bits give zero. Identical bits give one half.\par
The midpoint, one quarter, minimises the largest possible absolute error. Every other guess does worse at one of the two endpoints. This simple decision is the pattern behind \hyperlink{cite.bib-4}{IV, Theorem~1.10}. For a fixed report, optimise the desired expectation over all compatible states. The interval between the two extreme values is exact.\par
\subhead{What counts as an available reading?}
If the data give expectations of some effects, they give expectations of their real linear combinations as well. A product of effects may demand a new experiment. The algebra they generate can therefore be much larger than the span actually measured. \hyperlink{cite.bib-4}{IV, Theorem~1.2} and \hyperlink{cite.bib-4}{IV, Proposition~1.3} are the place to start.\par
Now allow independent error bounds on the reported numbers, with every simultaneous error inside the box permitted. For a Hermitian target and the full state space, \hyperlink{cite.bib-4}{IV, Proposition~1.12} finds a globally optimal decoder among affine combinations of the readings. One pays both for the operator left unmatched and for amplification of the allowed errors.\par
As a small example, a direct reading of a bit's probability with error at most one tenth gives the interval from $0.4$ to $0.6$ when it reports $0.5$. No universal rule can have smaller worst-case error than one tenth, since both endpoints can give this report. The direct reading achieves the bound.\par
This is a forecast with imperfect data. An equality theorem with exact probabilities, such as the setting count in Chapter 5, answers a separate question.\par
\clearpage
\renewcommand{\accentname}{clay}\renewcommand{\running}{What a receiver can learn}\renewcommand{\division}{A Guide to the Framework}
\pdfbookmark[2]{How deep must the record go?}{bmch11s1}
\hypertarget{ch11s1}{}\label{ch11s1}
\kicker{CHAPTER 11}\topic{How deep must the record go?}
A fixed instrument supplies a state change for each recorded outcome. Work backwards from the final yes-or-no test to ask what probability it reads on the initial state. For complete outcome strings start with the identity, pull it back through every possible last branch and repeat.\par
The real span of these effects grows until one step adds no direction. Because the branch maps are fixed and linear, it can never grow again after that. On a space of Hermitian tests of real dimension $d_{\rm sa}$, the identity already supplies one direction. \hyperlink{cite.bib-4}{IV, Theorem~3.1} gives the depth bound $d_{\rm sa}-1$.\par
For a single two-level system the real dimension is four. Equality of the branch probabilities through depth three suffices for all longer strings of the fixed instrument. A state-recomputed act can change the very map one would pull back. That proof then loses its premise.\par
\subhead{The other side of the instrument}
Writing is itself an operation. \hyperlink{cite.bib-4}{IV, Proposition~4.3} gives a two-act transfer preserving entanglement with a bystander. \hyperlink{cite.bib-4}{IV, Theorem~4.4} and \hyperlink{cite.bib-4}{IV, Proposition~4.5} ask how to copy two orthogonal labels into a ready pointer in one binary act.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-4\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.41848\usable}>{\raggedright\arraybackslash}p{0.30221\usable}>{\raggedright\arraybackslash}p{0.27895\usable}@{}}\toprule
\color{\accentname}\bfseries Writer & \color{\accentname}\bfseries Common mean & \color{\accentname}\bfseries Required extent\\\midrule
Reflection & $0.707107$ & $1.782214$\\\addlinespace[2.8pt]
Shortest in the stated class & $0.642708$ & $1.541424$\\
\bottomrule\end{tabular}\par\endgroup
The optimum depends on the ready bit, pointer and allowed operation. Copying basis labels coherently generally produces correlations on superposed inputs. It does not produce two independent copies of an arbitrary unknown state.\par
For the reverse engineering problem read \hyperlink{cite.bib-4}{IV, Theorem~4.7} and \hyperlink{cite.bib-4}{IV, Proposition~4.8} together. Finite-copy exact implementation of an active native act fails on the full state space. Uniform approximation is possible with more identically prepared inputs. The quantitative estimate and the role of a bystander are given in Chapter 3.\par
\clearpage
\renewcommand{\accentname}{clay}\renewcommand{\running}{What a receiver can learn}\renewcommand{\division}{A Guide to the Framework}
\pdfbookmark[2]{How much could be hidden outside a record?}{bmch11s2}
\hypertarget{ch11s2}{}\label{ch11s2}
\kicker{CHAPTER 11}\topic{How much could be hidden outside a record?}
Keep an entire instrument and every one of its possible histories fixed. Add a new cell in a pure state and let every step act as the identity there. The reader sees the same law, even for the longest strings. Yet the cost of the full preparation rises by the logarithm of the new cell's dimension.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-4\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.29675\usable}>{\raggedright\arraybackslash}p{0.31238\usable}>{\raggedright\arraybackslash}p{0.3905\usable}@{}}\toprule
\color{\accentname}\bfseries Extra hidden levels & \color{\accentname}\bfseries Added cost in natural units & \color{\accentname}\bfseries Change in any recorded probability\\\midrule
Two & $0.6931$ & Zero\\\addlinespace[2.8pt]
Four & $1.3863$ & Zero\\\addlinespace[2.8pt]
Sixteen & $2.7726$ & Zero\\
\bottomrule\end{tabular}\par\endgroup
There is a lower bound in the other direction. If the complete stage has dimension $D$ and the occupied support has at most $d$ dimensions, the entropy cannot exceed $\log d$. The cost is at least $\log(D/d)$. Equality requires a uniform state on a support of dimension $d$. Read \hyperlink{cite.bib-4}{IV, Proposition~2.5} for both statements.\par
\subhead{When is a hidden cell irrelevant?}
When each operation uses only the current unread state of its declared support, trace the final question backwards. Include the full support of each step that touches a part already required. Ignore steps on disjoint parts. The initial state on this accumulated set suffices, even though every local slope may be recomputed. See \hyperlink{cite.bib-4}{IV, Proposition~2.2} and \hyperlink{cite.bib-4}{IV, Theorem~5.1}.\par
A cell can belong to that set without actually changing the answer. To establish influence, find an allowed variation that changes the final reading. The direct intervention in Chapter 1 is an example of how a formerly invisible association can become relevant when the list of allowed operations changes.\par
\clearpage
\renewcommand{\accentname}{clay}\renewcommand{\running}{Mathematics of Relational Organisation}\renewcommand{\division}{A Guide to the Framework}
\pdfbookmark[1]{12. Five ways to persist}{bmch12}
\hypertarget{ch12}{}\label{ch12}
\kicker{PART TWO\quad / \quad CHAPTER 12}\bigtitle{Five ways to persist}
\textbf{Source V, \emph{Persistence, Formation and Release}.} A group can keep its name while its members change. A response can preserve a reading while the underlying state moves. In the finite models these statements lead to different tests.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-4\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.27648\usable}>{\raggedright\arraybackslash}p{0.55307\usable}>{\raggedright\arraybackslash}p{0.17009\usable}@{}}\toprule
\color{\accentname}\bfseries Meaning of persistence & \color{\accentname}\bfseries Question to ask & \color{\accentname}\bfseries Starting result\\\midrule
Retained reading & Which observables are fixed by the response? & \hyperlink{cite.bib-5}{V,~1.3}\\\addlinespace[2.8pt]
Correlation component & Which parts refuse to factor into independent groups? & \hyperlink{cite.bib-5}{V,~4.1}\\\addlinespace[2.8pt]
Protected sector & Does every permitted contact keep every supported input inside? & \hyperlink{cite.bib-5}{V,~5.8}\\\addlinespace[2.8pt]
Minimal output cost & Which pure inputs give the least cost at the output? & \hyperlink{cite.bib-5}{V,~5.9}\\\addlinespace[2.8pt]
Survival record & Did the group pass every check so far? & \hyperlink{cite.bib-5}{V,~8.4}\\
\bottomrule\end{tabular}\par\endgroup
Try the distinction between protection and selection first. In the response of \hyperlink{cite.bib-5}{V, Theorem~5.9} a sector can be exactly the set of pure inputs minimising output cost at a given positive extent, while population immediately leaks from it. In \hyperlink{cite.bib-5}{V, Theorem~5.11} a whole family of responses gives identical records for instruments confined to diagonal populations. Changing the damping of coherences changes whether that same sector minimises cost. Even the cost assigned to the channel through its Choi state can decrease as the selection property is lost.\par
\subhead{Which parts belong together?}
The finest partition for independence of a state and the finest partition for independent response need not agree. Imagine two initially independent cells that a joint operation will couple. Their present factorisation does not settle which responses can be implemented separately. Read \hyperlink{cite.bib-5}{V, Theorem~4.3} and \hyperlink{cite.bib-5}{V, Proposition~4.4} for how to combine these two requirements into a common partition.\par
\clearpage
\renewcommand{\accentname}{clay}\renewcommand{\running}{Five ways to persist}\renewcommand{\division}{A Guide to the Framework}
\pdfbookmark[2]{What separation costs}{bmch12s1}
\hypertarget{ch12s1}{}\label{ch12s1}
\kicker{CHAPTER 12}\topic{What separation costs}
Take two qubits in the pure state $(|00\rangle+|11\rangle)/\sqrt2$. Each marginal is the blank $I/2$. On two three-level cells the same equally weighted Schmidt alternatives give marginals $\operatorname{diag}(1/2,1/2,0)$, uniform only on their two-dimensional supports.\par
We want the product of those same marginals. Its rank is four. Any unitary on the pair keeps the joint state pure, so the requested change requires a larger stage.\par
If the added environment begins pure and the complete evolution keeps purity, it must have at least four dimensions to carry the four orthogonal alternatives. For a pure input with Schmidt rank $r$, the same argument gives $r^2$. The construction in \hyperlink{cite.bib-5}{V, Theorem~7.4} supplies the matching resource.\par
Write $\lambda_i$ for the nonzero marginal eigenvalues. For a sufficiently large pure environment, total dimension $D$ and $r>1$, \hyperlink{cite.bib-5}{V, Theorem~7.6} gives the infimum of total absolute native extent as
\[\frac{\arccos\sqrt{\sum_i\lambda_i^3}}{\sqrt{V_D}} .\]
Here $V_D$ is maximum squared speed. For two equal weights the angle in the numerator is $\pi/3$. Finite words approach the infimum with exact final marginals and no finite word reaches the infimum.\par
\subhead{How often should one check?}
In \hyperlink{cite.bib-5}{V, Proposition~8.5} a rank-one survival test repeated after short unitary intervals at fixed total extent has survival tending to one. The loss per short interval begins quadratically. For the particular dissipative response in \hyperlink{cite.bib-5}{V, Proposition~8.6} the loss begins linearly. The limiting survival is $e^{-s\gamma t}$, where $s$ is the dimension outside the sector and $\gamma$ the response rate. More frequent checks leave a finite loss.\par
For a growing sequence of stages, \hyperlink{cite.bib-5}{V, Theorem~9.1} through \hyperlink{cite.bib-5}{V, Proposition~9.3} distinguish summable local comparison errors from compatibility of states and from control of a closed trace. Passing from finite studies to a limit needs its own estimate.\par
\clearpage
\renewcommand{\accentname}{clay}\renewcommand{\running}{Mathematics of Relational Organisation}\renewcommand{\division}{A Guide to the Framework}
\pdfbookmark[1]{13. Clocks and the arrival of a record}{bmch13}
\hypertarget{ch13}{}\label{ch13}
\kicker{PART TWO\quad / \quad CHAPTER 13}\bigtitle{Clocks and the arrival of a record}
\textbf{Source VI, \emph{Clocks and the Transfer of Records}.} Place a receiver beyond a link. At launch it has no signal and the first change of amplitude cannot reach it. How quickly can it receive the entire signal, and what path must it follow?\par
For a fixed finite Hermitian generator let $\sigma$ be its standard deviation in the initial pure state. If the stated delay holds and the receiver is certain to be occupied at $T$, then $\sigma T\ge\pi/\sqrt2$. At equality \hyperlink{cite.bib-6}{VI, Theorem~4.1} forces the whole curve and an exact return of the initial vector at $2T$ in the centred phase convention.\par
\plate{delivery}\vspace{-3pt}\figcap{7}{Receipt at the sharp delay bound. At half the delivery extent the chance of receipt is one quarter. Complete receipt is followed by an exact return.}
The receiving probability is $\sin^4(\pi t/(2T))$. Its fourth-order start is a visible sign of the delay. In the graph model of \hyperlink{cite.bib-6}{VI, Proposition~4.2}, a single active bit starts at the sender. \hyperlink{cite.bib-6}{VI, Theorem~4.3} identifies the links that attain the delay bound. If $W$ is the sum of the link strengths, the separate bound $WT\ge\sqrt2\,\pi$ is attained only at the first perfect receipt on two equal links through one intermediate.\par
There is also a route through records. On the specified contact graph assume perfect delayed receipt, nondecreasing occupation of each intermediate up to delivery, and joint occupation of each distinct pair of intermediates vanishing faster than the sixth power at launch. \hyperlink{cite.bib-6}{VI, Theorem~4.4} then forces the same link conditions and sharp curve without an initial demand for optimal speed.\par
\clearpage
\renewcommand{\accentname}{clay}\renewcommand{\running}{Clocks and the arrival of a record}\renewcommand{\division}{A Guide to the Framework}
\pdfbookmark[2]{A longer period and a clearer reading}{bmch13s1}
\hypertarget{ch13s1}{}\label{ch13s1}
\kicker{CHAPTER 13}\topic{A longer period and a clearer reading}
Would doubling the period of a clock with unchanged tick make it easier to tell the time? It gives the reader more distinct labels to choose from. It can also make the receiver states harder to distinguish.\par
Book VI, section 1.5, constructs an exhaustive Fourier counter of size $N=2^k$. Its spectral weights are proportional to $e^{2\delta j/N}$ for $j=0,\ldots,N-1$, with fixed spacing parameter $\delta>0$.\par
Choose the label to be guessed \textbf{uniformly} from the $N$ clock positions. Given one copy of the entire receiving side, choose the measurement and decision rule that maximise the average probability of a correct guess. For this prior the optimum is
\[P_{\rm guess}=\frac{\tanh(\delta/2)}{N\tanh(\delta/(2N))}.\]
For example, take $\delta=2$.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-4\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.28559\usable}>{\raggedright\arraybackslash}p{0.49194\usable}>{\raggedright\arraybackslash}p{0.2221\usable}@{}}\toprule
\color{\accentname}\bfseries Number of labels & \color{\accentname}\bfseries Best chance of a correct report & \color{\accentname}\bfseries Chance of error\\\midrule
Two & $0.8240$ & $0.1760$\\\addlinespace[2.8pt]
Four & $0.7774$ & $0.2226$\\\addlinespace[2.8pt]
Eight & $0.7656$ & $0.2344$\\\addlinespace[2.8pt]
Sixteen & $0.7626$ & $0.2374$\\\addlinespace[2.8pt]
Limiting value & $0.7616$ & $0.2384$\\
\bottomrule\end{tabular}\par\endgroup
The limiting success probability is $2\tanh(\delta/2)/\delta$, strictly below one for fixed positive $\delta$. Changing the label probabilities changes the problem. With two positions and prior probabilities $0.9,0.1$, always naming the first already succeeds with probability $0.9$.\par
The perfectly registered list of Chapter 9 allows weight outside the list. Changing that condition changes what perfect registration means.\par
A clock's period, the number of labels it offers, the reliability of one report and the archive space required to keep many reports are four separate resources. A longer period by itself settles only the first.\par
\clearpage
\renewcommand{\accentname}{clay}\renewcommand{\running}{Clocks and the arrival of a record}\renewcommand{\division}{A Guide to the Framework}
\pdfbookmark[2]{What a clock can certify}{bmch13s2}
\hypertarget{ch13s2}{}\label{ch13s2}
\kicker{CHAPTER 13}\topic{What a clock can certify}
A counter visiting the positions in the right order can still leave a receiver's future open. In \hyperlink{cite.bib-6}{VI, Theorem~2.2} keep the old label weights and the allowed new words for each label. Across the specified recording continuations every probability assignment on the allowed words with those old weights is possible.\par
For example, if one old label permits all four two-bit words, the conditional law could concentrate on one word, divide equally between two, or assign arbitrary nonnegative weights summing to one. Additional information about the contact has to choose among them.\par
\subhead{A report at the receiving end}
A four-site relay in \hyperlink{cite.bib-6}{VI, Construction~5.2} reaches identical site probabilities at two different extents. The onward currents are opposite. A joint current test or the calibrated return information in \hyperlink{cite.bib-6}{VI, Theorem~5.3} can restore what the individual populations missed. Chapters 1 and 6 of the present book give two routes into the problem of direction.\par
\subhead{A decision made from inside}
In one finite network two observers must recognise a handover before contact. Each sees only changes of its own local view and keeps a memory. In a separate task a reader chooses horizons on equivalent trials to determine a whole future binary profile.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-4\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.27648\usable}>{\raggedright\arraybackslash}p{0.55307\usable}>{\raggedright\arraybackslash}p{0.17009\usable}@{}}\toprule
\color{\accentname}\bfseries Task & \color{\accentname}\bfseries Exact resource & \color{\accentname}\bfseries Source\\\midrule
Autonomous recognition & Four memory states for A and three for D, with the current views available & \hyperlink{cite.bib-6}{VI,~6.1}\\\addlinespace[2.8pt]
Choosing horizons on the 27 triples & Six fixed queries or five chosen successively & \hyperlink{cite.bib-6}{VI,~6.2}\\
\bottomrule\end{tabular}\par\endgroup
These numbers have different units. A horizon chosen after seeing an earlier probability uses an experimental freedom that the autonomous observer may lack. A clock can also be restored at the expense of new storage elsewhere. For a complete count of that storage return to the funded cycle in \hyperlink{cite.bib-6}{VI, Construction~3.3}.\par
\clearpage
\renewcommand{\accentname}{clay}\renewcommand{\running}{Mathematics of Relational Organisation}\renewcommand{\division}{A Guide to the Framework}
\pdfbookmark[1]{14. What makes a group identifiable?}{bmch14}
\hypertarget{ch14}{}\label{ch14}
\kicker{PART TWO\quad / \quad CHAPTER 14}\bigtitle{What makes a group identifiable?}
\textbf{Source VII, \emph{The Organisation of Matter}.} If two places always show different labels in one basis, we could have put a red label in one and a blue label in the other. What happens if we ask the same coincidence question in a superposition basis?\par
For two two-level cells use the three directions $|0\rangle$, $|1\rangle$ and $(|0\rangle+|1\rangle)/\sqrt2$. In each test ask whether \textbf{both} cells pass the same one-dimensional projection. The product $|01\rangle$ passes neither of the first two coincidences. It gives the third with probability one quarter. The antisymmetric state gives zero for all three.\par
For $k\ge2$ levels take the $k$ basis directions and the normalised sums of each pair. The $k(k+1)/2$ coincidence effects in \hyperlink{cite.bib-7}{VII, Theorem~1.6} are minimal among such rank-one tests for this kernel. Their sum vanishes exactly on the antisymmetric space. Its least positive eigenvalue is
\[\gamma_k=\frac{k+2-\sqrt{(k+2)^2-8}}4 .\]
Let $\delta$ be an upper bound on the sum of the measured coincidence probabilities. The weight outside the antisymmetric space is then at most $\delta/\gamma_k$. This gives a quantitative interpretation to a nearly perfect exclusion record.\par
\subhead{Another route to a complete fold}
Suppose there are between two and $k$ matched constituents, the ambient state is pure and the exchanges are coherent. Consider all tests of the composite commuting with every pair exchange. Require stationarity under \textbf{every native subfamily} in that algebra. \hyperlink{cite.bib-7}{VII, Theorem~2.1} and \hyperlink{cite.bib-7}{VII, Corollary~2.2} force exactly $k$ constituents and the antisymmetric complete fold. Testing one exchange for stationarity would be much weaker.\par
\clearpage
\renewcommand{\accentname}{clay}\renewcommand{\running}{What makes a group identifiable?}\renewcommand{\division}{A Guide to the Framework}
\pdfbookmark[2]{What the conserved totals miss}{bmch14s1}
\hypertarget{ch14s1}{}\label{ch14s1}
\kicker{CHAPTER 14}\topic{What the conserved totals miss}
Take eight places, each empty or occupied. There are 256 configurations. Two menus of local conversion moves conserve exactly the same additive readings. Those readings have three independent integer generators. Group the configurations by the resulting triples.\par
\plate{sectors}\vspace{-3pt}\figcap{8}{Counting the same 256 arrangements in two ways. Seven of the 97 conserved triples each split into two connected sectors under the restricted menu. The other ninety remain intact.}
A permitted conversion may require an unoccupied intermediate place. A background occupation can block the path between two configurations without changing their conserved labels. In \hyperlink{cite.bib-7}{VII, Theorem~7.1} seven triples split. For example, the triple $(0,1,5)$ contains two sectors for the first menu and one for the second. Giving all additive totals still leaves a question about possible paths.\par
\subhead{What would it take to put the group back?}
In \hyperlink{cite.bib-7}{VII, Construction~5.3} the same recorded loads and position counts allow the two signed output groups to be independent or maximally correlated in the example. Phase carries information outside the counts. An intact known output can be returned with certainty. If four positions were copied to orthogonal records left outside the reversal, \hyperlink{cite.bib-7}{VII, Proposition~5.4} gives a best return probability of one quarter on the specified block.\par
The book also follows occupation changes through the ladder in \hyperlink{cite.bib-7}{VII, Proposition~3.3} and first departures in \hyperlink{cite.bib-7}{VII, Theorem~6.2} through \hyperlink{cite.bib-7}{VII, Theorem~6.5}. Together these calculations distinguish a load, the organisation carrying it and the history of how it moved.\par
\clearpage
\renewcommand{\accentname}{clay}\renewcommand{\running}{Mathematics of Relational Organisation}\renewcommand{\division}{A Guide to the Framework}
\pdfbookmark[1]{15. Several readings of one exchange}{bmch15}
\hypertarget{ch15}{}\label{ch15}
\kicker{PART TWO\quad / \quad CHAPTER 15}\bigtitle{Several readings of one exchange}
\textbf{Source VIII, \emph{Composite Exchange and Force Readings}.} Two whole systems exchange. The observer sees their exterior marks. How much of the motion is already determined by inventories of what each system contains?\par
In \hyperlink{cite.bib-8}{VIII, Construction~4.4} the patterns $F,H,T$ are three orthonormal vectors. Each table specifies a classical mixture of ordered products $|ij\rangle$, with row $i$ naming the first interior and column $j$ the second. Divide each entry by 48 to get its weight. There are no coherences between different products.\par
\plate{pairing}\vspace{-3pt}\figcap{9}{The highlighted diagonal is the weight of matching patterns. Both tables have row and column totals 11, 13 and 24 and exactly the same nine entries in different positions.}
The swap $V$ sends $|ij\rangle$ to $|ji\rangle$, so its expectation on that product is $|\langle i|j\rangle|^2$. Only matching pairs contribute. The mean $r$ thus rises from $24/48$ to $36/48$. The margins fix the two local states and the unchanged list of weights fixes the spectrum. The total correlation stays fixed too.\par
Prepare the interiors independently of the shells. For a blank shell and a separately prepared binary mark, the exchange mean is $r/2$.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-4\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.41988\usable}>{\raggedright\arraybackslash}p{0.28988\usable}>{\raggedright\arraybackslash}p{0.28988\usable}@{}}\toprule
\color{\accentname}\bfseries Reading & \color{\accentname}\bfseries First table & \color{\accentname}\bfseries Second table\\\midrule
Neutral angular rate & $0.510826$ & $0.788457$\\\addlinespace[2.8pt]
Fraction of the mark transferred at extent one & $6.38\%$ & $14.75\%$\\
\bottomrule\end{tabular}\par\endgroup
The rate rises by about 54.3 percent. The transferred fraction, the squared sine of half the phase, more than doubles. Coherence can alter the rate at fixed counts. Setting both off-diagonal entries between $|FH\rangle$ and $|HF\rangle$ in the first density to $0.02$ raises $r$ from $0.50$ to $0.54$.\par
\clearpage
\renewcommand{\accentname}{clay}\renewcommand{\running}{Several readings of one exchange}\renewcommand{\division}{A Guide to the Framework}
\pdfbookmark[2]{Approach, orientation and alignment}{bmch15s1}
\hypertarget{ch15s1}{}\label{ch15s1}
\kicker{CHAPTER 15}\topic{Approach, orientation and alignment}
Prepare each shell independently of the other and of the interior pair.\par
\textbf{Approach and signed change.} Give the second shell a transverse mark $1/4$ and a shared-axis component $1/2$. Give the first shell a shared-axis component $\pm2/3$. For positive interior overlap and sufficiently small positive extent both pairs approach. The second shell gains reference cost for $+2/3$ and loses it for $-2/3$. Read \hyperlink{cite.bib-8}{VIII, Theorem~2.2} and \hyperlink{cite.bib-8}{VIII, Proposition~2.7}.\par
\textbf{A scalar oscillation.} Start one shell blank and the other in $\rho(\theta)=(I+\theta X)/d$ for a traceless Hermitian direction $X$ and an admissible displacement $\theta$. In \hyperlink{cite.bib-8}{VIII, Theorem~3.1} the two offsets oscillate on opposite sides of their common midpoint. Write $C(\theta)=\log d-H(\rho(\theta))$ for the cost.\par
A cost proportional to $\theta^2$ obeys $\theta C'(\theta)=2C(\theta)$. For one distinguished level, take $X=d|0\rangle\langle0|-I$ with $d>2$. On $0<\theta<1$ the quantity
\[\theta C'(\theta)-2C(\theta)\]
changes from negative to positive at $\theta=(d-2)/(d-1)$ by \hyperlink{cite.bib-8}{VIII, Proposition~3.3}. At $d=3$, $\theta=1/2$ this difference vanishes, yet $C(1/2)=(\log 2)/3$ differs from its quadratic approximation $1/4$.\par
With dimension and mark calibrated, the coefficients of the cost curve through order $d$ recover the eigenvalues of $X$ by \hyperlink{cite.bib-8}{VIII, Theorem~3.5}. Those eigenvalues alone do not name its eigenvectors.\par
\textbf{Alignment.} In \hyperlink{cite.bib-8}{VIII, Proposition~6.1} rotating one constituent of one interior through angle $\alpha$ in the specified three-dimensional representation changes the overlap to
\[R=r\left(\frac{1+2\cos\alpha}{3}\right)^2 .\]
Every individual constituent stays blank. Near alignment, $R/r=1-2\alpha^2/3+O(\alpha^4)$ for $r>0$. The neutral clock rate slows quadratically.\par
Interpreting approach as a spatial force requires a position reading, a time calibration and a law relating the readings to motion.\par
\clearpage
\renewcommand{\accentname}{clay}\renewcommand{\running}{Mathematics of Relational Organisation}\renewcommand{\division}{A Guide to the Framework}
\pdfbookmark[1]{16. How to compare descriptions}{bmch16}
\hypertarget{ch16}{}\label{ch16}
\kicker{PART TWO\quad / \quad CHAPTER 16}\bigtitle{How to compare descriptions}
Can a neutral mark on two binary shells predict an oscillation on two shells of dimension $n$?\par
Keep the same interior state $\Gamma$, interior swap $V$, matching and unit of extent. Write $R=\operatorname{Tr}(\Gamma V)$. In each experiment, $k=2$ or $n$, prepare the product $\Gamma\otimes(I_k/k)\otimes\tau_k$ with a nonzero mark on $\tau_k$.\par
The shell swap has mean $\operatorname{Tr}[(I_k/k)\tau_k]=1/k$. Independence from the interiors gives whole exchange mean $R/k$ and angular frequency $\nu_k=2\operatorname{atanh}(|R|/k)$. Thus, as in Book VIII, section 6.2,
\[2\tanh(\nu_2/2)=n\tanh(\nu_n/2)=|R| .\]
For example, a neutral frequency $\log(11/5)$ gives $|R|=3/4$. With three levels the scalar prediction is $\log(5/3)$.\par
\subhead{Which experimental promise matters?}
Now correlate the first shell with the interiors. Mix the positive and negative interior signs with weights $3/4,1/4$, so $R=1/2$. Write $\rho(x)=(I+xZ)/2$ with $Z=\operatorname{diag}(1,-1)$. Give the first shell states $\rho(1/3)$ and $\rho(-1)$ respectively. Prepare the second independently in $\rho(1/2)$.\par
The shell pair has state $(I/2)\otimes\rho(1/2)$. Preparing this pair independently of the interiors would give whole mean $1/4$. Here $\operatorname{Tr}[\rho(x)\rho(y)]=(1+xy)/2$ gives conditional shell swap means $7/12$ and $1/4$, hence whole mean
\[\tfrac34\cdot\tfrac7{12}-\tfrac14\cdot\tfrac14=\tfrac38 .\]
The binary frequency is again $\log(11/5)$. The product formula would give $3/4$ for the overlap. An independent three-level probe on these interiors gives $\log(7/5)$ and recovers the actual $1/2$.\par
Orientation also matters. With independent preparations and binary orientation product $1/3$, the shell swap mean is $(1+1/3)/2$. At $|R|=3/4$ the uncorrected reading $2\tanh(\nu_2/2)$ becomes one. Dividing by the known factor $1+1/3$ restores three quarters.\par
\clearpage
\renewcommand{\accentname}{clay}\renewcommand{\running}{How to compare descriptions}\renewcommand{\division}{A Guide to the Framework}
\pdfbookmark[2]{What can the same reading leave open?}{bmch16s1}
\hypertarget{ch16s1}{}\label{ch16s1}
\kicker{CHAPTER 16}\topic{What can the same reading leave open?}
In the frequency comparison, the preparation tells us how each instrument responds to the same interior overlap. What happens if we know only that two instruments share a source?\par
\subhead{One source, two receivers}
In \hyperlink{cite.bib-8}{VIII, Theorem~5.1} the source has a signed mean $m$. Each receiver reports a sign, $+1$ or $-1$. The first sign has mean $ms$ and the second has mean $mt$. The factors $s$ and $t$ describe how strongly the two receivers respond. Fix $m=4/5$ and $s=1/2$. Change only the coupling of the second receiver.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-4\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.38698\usable}>{\raggedright\arraybackslash}p{0.30633\usable}>{\raggedright\arraybackslash}p{0.30633\usable}@{}}\toprule
\color{\accentname}\bfseries Second response $t$ & \color{\accentname}\bfseries First mean $ms$ & \color{\accentname}\bfseries Second mean $mt$\\\midrule
$3/4$ & $2/5$ & $3/5$\\\addlinespace[2.8pt]
$1/4$ & $2/5$ & $1/5$\\
\bottomrule\end{tabular}\par\endgroup
The first receiver gives the same distribution in both trials. To predict the second mean from the first, it suffices to know the ratio $t/s$. Chapter 6 uses just such a calibration to test where a clock was coupled.\par
\subhead{What if we keep the whole history?}
In \hyperlink{cite.bib-5}{V, Theorem~5.11} two processes give the same probabilities for every finite history of a specified class of tests. Each allowed intervention preserves diagonal observables when we work backwards from a reading. The processes can still damp the off-diagonal entries at different rates. This can change which pure inputs minimise the output cost. More trials of the permitted tests cannot settle that question.\par
The same care is needed when a physical description assigns a \textbf{mass} to an organisation. Which retained loads, resistance to a specified change or calibrated response does the number summarise? What warrants carrying that assignment to a second instrument? A shell reading alone supplies neither a distance scale nor a unit of duration.\par
\clearpage
\renewcommand{\accentname}{clay}\renewcommand{\running}{How to compare descriptions}\renewcommand{\division}{A Guide to the Framework}
\pdfbookmark[2]{The question to take away}{bmch16s2}
\hypertarget{ch16s2}{}\label{ch16s2}
\kicker{CHAPTER 16}\topic{The question to take away}
The two observers at the table in Chapter 7 can now give a precise account of what their sheets support. A pair of totals answers a question about frequency. Pairing by trial answers a question about agreement. Timing within a trial adds order. Predictions about a new connection depend on the rules of contact.\par
The same distinctions organise much less familiar problems.\par
\textbf{A past may be recoverable without keeping a complete history.} Silent attempts can be compressed when the relevant changes are recorded. The required memory depends on which later questions must remain answerable.\par
\textbf{A present may determine motion once an encounter is selected.} Many encounters can still be admissible. Finding a rule that selects one is a separate mathematical problem.\par
\textbf{An identity may survive one intervention and fail another.} Conservation of all additive loads can coexist with a blocked transition. Reversibility can depend on whether an old position record remains accessible.\par
\textbf{A shared response may be tested across instruments.} One exchange can predict an approach, a signed change or a frequency under different preparations. The most informative comparison keeps enough fixed to risk a wrong prediction.\par
In our opening experiment every uninterrupted shell reading was already available. Watching longer could add nothing. A single common intervention turned an invisible association into the difference between one chance in four and three in four.\par
The purpose of a useful record is to preserve the distinctions that will matter when we act. That claim has a test. Give the same record to two possible preparations, allow the same operation, and ask whether the next answer must agree.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Mathematics of Relational Organisation}\renewcommand{\division}{Research record}
\pdfbookmark[0]{Checking a result}{bmaudit}
\hypertarget{audit}{}\label{audit}
\bigtitle{Checking a result}
The Lean 4 library covers the eight books and this paper. Its index links 417 numbered entries in the books and seven passages here to formal statements. Each key below opens one theorem. Consult the full selection in the index for its hypotheses and supporting results.\par
\par\begingroup\sffamily\fontsize{9.9}{12.2}\selectfont
\setlength\usable{\dimexpr\linewidth-4\tabcolsep\relax}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.18988\usable}>{\raggedright\arraybackslash}p{0.23988\usable}>{\raggedright\arraybackslash}p{0.56988\usable}@{}}\toprule
\color{\accentname}\bfseries Index key & \color{\accentname}\bfseries Passage & \color{\accentname}\bfseries What to check\\\midrule
\href{https://github.com/Mathematics-of-Relational-Organisation/relational-organisation-lean-formalisation/blob/v1.0.0/RelationalOrganisation/Guide/Proofs/OpeningExperiment.lean#L65}{5.opening} & The two trials & Two preparations with identical free histories give $3/4$ and $1/4$ after the same intervention.\\\addlinespace[2.8pt]
\href{https://github.com/Mathematics-of-Relational-Organisation/relational-organisation-lean-formalisation/blob/v1.0.0/RelationalOrganisation/Guide/Proofs/ChannelClassification.lean#L14}{5.1} & Theorem 1 & The unordered pair of tables determines all future shell readings and conversely.\\\addlinespace[2.8pt]
\href{https://github.com/Mathematics-of-Relational-Organisation/relational-organisation-lean-formalisation/blob/v1.0.0/RelationalOrganisation/Guide/Proofs/ChannelChoices.lean#L39}{5.2} & Theorem 2 & For a known marginal of rank $k$ and exact calibrated probes, the sharp counts are $2k^2-1$ fixed and $k^2$ adaptive.\\\addlinespace[2.8pt]
\href{https://github.com/Mathematics-of-Relational-Organisation/relational-organisation-lean-formalisation/blob/v1.0.0/RelationalOrganisation/Guide/Proofs/ChannelClassification.lean#L45}{5.3} & Corollary 3 & For a matched sign mean, replacement preserves all continuations exactly when the difference table equals the sign mean times the shell state.\\\addlinespace[2.8pt]
\href{https://github.com/Mathematics-of-Relational-Organisation/relational-organisation-lean-formalisation/blob/v1.0.0/RelationalOrganisation/Guide/Proofs/ChannelSensitivity.lean#L32}{5.sensitivity} & One contact & A bound on the extent limits the effect of a replacement error after a common control.\\\addlinespace[2.8pt]
\href{https://github.com/Mathematics-of-Relational-Organisation/relational-organisation-lean-formalisation/blob/v1.0.0/RelationalOrganisation/Guide/Proofs/ChannelClassification.lean#L73}{5.4} & Theorem 4 & With an independent start, a repeat tests replacement by comparing complete shell states.\\\addlinespace[2.8pt]
\href{https://github.com/Mathematics-of-Relational-Organisation/relational-organisation-lean-formalisation/blob/v1.0.0/RelationalOrganisation/Guide/Proofs/ChannelForecast.lean#L21}{6.forecast} & The fourth reading & For four calibrated tests on a common preparation, three probabilities determine the fourth.\\
\bottomrule\end{tabular}\par\endgroup
{\sffamily\small\href{https://doi.org/10.5281/zenodo.25309815}{Lean 4 library 1.0.0\enspace 10.5281/zenodo.25309815}\hfill\href{https://github.com/Mathematics-of-Relational-Organisation/relational-organisation-lean-formalisation}{GitHub}\quad\href{https://github.com/Mathematics-of-Relational-Organisation/relational-organisation-lean-formalisation/blob/v1.0.0/claims.tsv}{Claim index}\quad\href{https://github.com/Mathematics-of-Relational-Organisation/relational-organisation-lean-formalisation/blob/v1.0.0/SCOPE.md}{Scope notes}\par}
\subhead{Following a proof}
Compare \hyperlink{cite.bib-8}{VIII, Proposition~1.3} with Theorem 4 in Chapter 5. Start with the independent preparation in the repeat test. Drop that assumption and a correlated preparation can pass every repeat while another allowed probe distinguishes it. The entry 5.4 includes both arguments.\par
The kernel replay checked 2,165 modules and 37,598 logical declarations, including generated helpers. An index entry can refer to a definition, an example or one step in a proof. Read the statement before applying it to a new preparation.\par
The original joint replay checked 350 modules and 13,951 logical declarations from the eight books alone. The numerical companion preserves that earlier record separately.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Mathematics of Relational Organisation}\renewcommand{\division}{Research record}
\pdfbookmark[0]{Proofs, calculations and acknowledgements}{bmcredits}
\hypertarget{credits}{}\label{credits}
\topic{Proofs, calculations and acknowledgements}
\subhead{What has been proved here}
Chapters 5 and 6 prove the two-table criterion, the probe counts, the replacement and repeat tests, and the forecast. The fixed-setting threshold uses classical real phase retrieval. Page 80 links these arguments to Lean statements.\par
\subhead{What the numerical companion checks}
The Python programs compare the sixteen-dimensional evolution with both orders of the tables. They check the repeat test, its correlated counterexample, reconstruction at ranks one to four, the forecast and its error bound. They run forty seeded trials and enumerate all 256 occupations in both conversion networks.\par
Run the two programs in \emph{examples} to reproduce the calculated data.\par
{\sffamily\fontsize{9.2}{12}\selectfont \textbf{Working paper}\enspace\href{https://doi.org/10.5281/zenodo.25259702}{doi.org/10.5281/zenodo.25259702}\hfill \textbf{Python}\enspace\href{https://doi.org/10.5281/zenodo.25259704}{doi.org/10.5281/zenodo.25259704}\par\nobreak\vspace{-3pt}\noindent\url{https://github.com/Mathematics-of-Relational-Organisation/mathematics-of-relational-organisation}\par}
\subhead{Acknowledgements}
The late Professor Grygoriy M. Zholtkevych read my early work with care at a time when it had received little response. His invitation to pursue those ideas together gave me lasting encouragement.\par
Our collaboration led to \emph{Variational Algebraic Quantum Dynamics}, an unfinished and unpublished manuscript on the operator-algebraic foundations of observation and the relation between finite records and infinite systems.\par
I remember with gratitude the wisdom of his counsel, the generosity with which he shared his experience and the scientific curiosity that animated our discussions.\par
\subhead{Authorship and use of AI}
Serdar Yaman developed the framework, chose the research questions and directed the work. He used large language models and AI agents extensively to develop and refine mathematical definitions, theorem statements and proofs, to produce the Lean proofs for the books and this paper, and to prepare the software, figures and text.\par
The author takes responsibility for the mathematics, software and interpretations.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Mathematics of Relational Organisation}\renewcommand{\division}{Research record}
\pdfbookmark[0]{Research method}{bmmethod}
\hypertarget{method}{}\label{method}
\bigtitle{Research method}
The research often begins with the gap between detecting an effect and identifying its cause. A swimmer may feel a disturbance in the water or see a pattern of waves on the surface. How much of a passing vessel's motion can be inferred from either observation? The problem can be made precise by asking which trajectories would be indistinguishable at the resolution available to the swimmer.\par
A second question concerns who can use the information. An observer may infer the direction of illumination from the shadow cast by an object of known shape and position. The same shadow could fall on a wall or on an array of light sensors. What the pattern reveals to the observer and what the receiving surface can register are distinct questions.\par
When a mechanism remains unexplained, the inquiry turns to what the current model takes for granted. A model that assigns a record to each encounter can establish what the record determines. To explain how the record forms, a further model must show how different encounters leave the receiver in distinguishable states. What served as an input to the first model becomes a result to be derived in the second.\par
Logical analysis identifies the conditions a proposed mechanism requires. Implementing the rules in a computational model makes it possible to vary those conditions and search for counterexamples. The next step is to formulate precise conjectures and establish how far the results of individual calculations generalise. Selected proofs are formalised in Lean.\par
\clearpage
\renewcommand{\accentname}{sea}\renewcommand{\running}{Mathematics of Relational Organisation}\renewcommand{\division}{References}
\pdfbookmark[0]{References}{bmrefs}
\hypertarget{refs}{}\label{refs}
\bigtitle{References}
\subhead{The eight books}\begingroup\fontsize{10.6}{13.4}\selectfont\setlength\parskip{6pt}
All eight books are by Serdar Yaman. The DOIs below identify the cited editions of the working papers. Each book has a separate software record.\par
\endgroup

\subhead{Formal proofs}
Serdar Yaman. The Mathematics of Relational Organisation — Lean 4 Formalisation. Version 1.0.0.\par{\sffamily\small\href{https://doi.org/10.5281/zenodo.25309815}{doi.org/10.5281/zenodo.25309815}\quad\href{https://github.com/Mathematics-of-Relational-Organisation/relational-organisation-lean-formalisation/tree/v1.0.0}{GitHub tag v1.0.0}\par}
\par{\sffamily\small\color{muted}Review update \textperiodcentered{} 19 December 2026. Added literature comparisons and clarified the receiver and forecast assumptions. The mathematical results are unchanged.\par}
\vfill{\sffamily\small\color{muted}\copyright\ 2026 Serdar Yaman\hfill Working paper 1.0.0\enspace / \enspace December 2026\par}
\end{document}